%% file: tree-precision.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Congruence precision and entropy loss on a tree of tensor cuts},pdfauthor={Mark Gladden}}
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[proposition]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\tr}{\mathsf T}
\newcommand{\one}{\mathbf 1}
\newcommand{\bo}{\boxtimes}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\HH}{\mathbf H}
\newcommand{\pbar}{\overline{\Q}_p}
\newcommand{\ee}{\mathcal E}
\newcommand{\price}{\Pi}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Congruence precision and entropy loss\\on a tree of tensor cuts}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How many digits of an integral tensor power can one retain while losing a fixed amount of entropy per copy? For any noncrossing family of cuts we give a one-copy formula at a prime in terms of the elementary divisors of a tree representation. At infinity we identify the Frobenius error exponent using the Hilbert tree functional of Yan and Gan. We then require a single rational substitute to meet several local precision bounds. For a fixed weighted entropy test the limiting region is a box. For a joint demand the same separating weight must work at every place, up to arbitrarily small relaxations of the rates. With \(m\) cuts, failure can always be witnessed by at most \(m\) places, and products of diagonal matrices show that this bound is sharp. We also prove a height inequality for independently optimized rates and exhibit a four-site tensor for which all five cuts together give strictly greater precision than any single grouping of the intact sites.
\end{abstract}

\section{The approximation problem}\label{sec:intro}
For a matrix, a loss in logarithmic rank can be measured against precision by sorting the elementary divisors of its powers. For several tensor cuts one would like to perform the same calculation on each flattening. The retained directions must, however, come from a single substitute. Even the decision to merge two sites into one leg can change the answer. We study the case in which the cuts fit on a tree. This permits one to keep track of the two changes of basis at every internal edge.

A second question arises even for two disjoint cuts. Suppose one can retain a positive number of digits per copy at each of two primes by choosing a different substitute at each prime. Can a single substitute retain a positive rate at both? For the product of \(\diag(1,p)\) and \(\diag(1,q)\) on separate pairs of sites with distinct primes \(p,q\), the answer is no when the common entropy demand on the two first sites lies in \((0,\tfrac12\log 2]\). At each prime the constraint protects a different set of rows. Together these rows force enough entropy to rule out the required loss. Section~\ref{sec:joint} gives the general criterion and the exact tradeoff.

\subsection{Entropy demands}
Take finite coordinate spaces at \(k\ge2\) sites and a nonempty set \(\ee\) of distinct proper bipartitions. We assume that the cuts are pairwise noncrossing, meaning that some intersection of sides is empty for every pair. The sides \(S_e\) avoiding a fixed site are then nested or disjoint. Inclusion, with the full set adjoined, gives a rooted tree \(\T\) with edge set \(\ee\). Place each site at the smallest node containing it. The physical space \(P_v\) at a vertex \(v\) is the tensor product of the spaces placed there, or the scalar field if there are none. Write \(T\bo S\) for a product grouping corresponding sites, \(T_N=T^{\bo N}\), and \(r_e(T)\) for the flattening rank at \(e\). All logarithms are natural.

On \(n\) copies of the side \(S_e\), let \(P^e_\lambda\) denote the central isotypic projector for the partition \(\lambda\vdash n\) under permutations of the copies, extended by the identity elsewhere. Explicitly it is the character average with coefficients \(\dim[\lambda]\,\chi_\lambda(\sigma^{-1})/n!\), where \([\lambda]\) is the Specht module. The projectors commute, since conjugation by a permutation on a larger side fixes the central average on a smaller one. On invariant vectors complementary sides give the same projection, and each projector preserves simultaneous permutation invariance \cite[Lemma~6.7]{VZ}. Put
\[
 Z_{\boldsymbol\lambda}(T)=\Big(\prod_{e\in\ee}P^e_{\lambda_e}\Big)T_n,\qquad
 H(q)=-\sum_i q_i\log q_i,\qquad \HH(x)=(H(x_e))_{e\in\ee},
\]
with \(0\log0=0\). We use the noncrossing upper quantum functional of Christandl, Vrana and Zuiddam \cite[Definition~3.3]{CVZ} in logarithmic units. For a probability vector \(\theta\) on \(\ee\) let
\begin{equation}\label{eq:E}
 E^\theta(T)=\sup_{n,\boldsymbol\lambda:\ Z_{\boldsymbol\lambda}(T)\ne0}
                 \theta\cdot\HH(\boldsymbol\lambda/n),\qquad
 \K(T)=\{R\in\R^\ee:\theta\cdot R\le E^\theta(T)\ \text{for all }\theta\}.
\end{equation}
Use complex spaces for this test, also for rational inputs. Set \(E^\theta(0)=-\infty\) and \(\K(0)=\varnothing\). We keep the whole downward closure, so a relaxed demand can have negative coordinates. Edges of weight zero can be omitted by summing their commuting projectors. Section~\ref{sec:support} gives a one-copy description of \(\K\).

Fix a nonzero integral tensor \(T\). The demand is either a vector \(R\ge0\) in \(\K(T)\) or a number \(0\le a\le E^\theta(T)\) for a fixed \(\theta>0\). A sequence of substitutes \(Y_j\) at lengths \(N_j\to\infty\) must have one gap \(\gamma>0\) valid along the sequence. The respective requirements are
\begin{equation}\label{eq:loss}
 N_j(R-\gamma\one)\notin\K(Y_j)
 \qquad\text{or}\qquad
 E^\theta(Y_j)\le N_j(a-\gamma).
\end{equation}
At a prime \(p\) take integral substitutes and integers \(l_j\ge0\) such that \(Y_j\equiv T_{N_j}\pmod{p^{l_j}}\) entrywise. At infinity take rational substitutes and measure Frobenius error. Define
\begin{equation}\label{eq:thresholds}
 C_p=\sup\limsup_j\frac{l_j\log p}{N_j},\qquad
 C_\infty=\inf\liminf_j\frac{\log\norm{T_{N_j}-Y_j}_F}{N_j}.
\end{equation}
The extrema run over the indicated sequences. The gap may change between sequences. There is no symmetry or height condition on an individual substitute. Zero is allowed. For a single cut \(E^\theta=\log r_e\) on nonzero inputs by Schur--Weyl duality (the flattening is equivalent to a rank-\(r_e\) identity and the rectangular shapes attain the bound). Thus the condition requires an exponentially smaller rank than the rank specified by the demand.

\subsection{One-copy prices}
Write \(r_e=r_e(T)\). At each end \(i=(v,e)\) of \(e\) introduce a coordinate space \(V_i\) of dimension \(r_e\). A minimal presentation consists of vertex tensors (cores)
\(C_v\in P_v\otimes\bigotimes_{i=(v,e)} V_i\)
and nonsingular bilinear pairings \(D_e\) on the two ends of each edge. Contraction is to give \(T\). Use decreasing probability lists \(x_e\) of length \(r_e\), allowing zeros. In the two problems the respective sets \(\B\) of lists are
\[
 \HH(x)\ge R\qquad\text{or}\qquad \theta\cdot\HH(x)\ge a.
\]
For \(v_p(p)=1\), let \(b_p(D)\) be the \emph{increasing} list of elementary-divisor valuations times \(\log p\). Our finite price is
\begin{equation}\label{eq:finite}
 \price_p(T,x)=\sup\sum_e x_e\cdot b_p(D_e).
\end{equation}
Use presentations over \(\pbar\) with integral cores, allowing any finite extension and no integrality restriction on the pairings. The price can be infinite.

At infinity choose a center edge \(f\). At each vertex use as input the dual of the end pointing toward \(f\), using \(f\) at both its endpoints. Regard the core as a map from that input to its other factors. Require real presentations and operator norm at most one for each such map. With \(s(D)\) the decreasing list of log singular values put
\begin{equation}\label{eq:infinite}
 U_\infty^f(T,x)=\inf\sum_e x_e\cdot s(D_e),
 \qquad h_\infty^f(T,x)=U_\infty^f(T,x)+\tfrac12 H(x_f).
\end{equation}
These definitions use the standard Euclidean norms in the chosen coordinates.

\begin{main}[Precision and error]\label{thm:A}
For either feasible demand,
\[
 \boxed{\displaystyle C_p=\min_{x\in\B}\price_p(T,x),\qquad
 C_\infty=\max_{x\in\B}h_\infty^f(T,x).}
\]
Only lists in the common finite domain \(\D(T)\) of Proposition~\ref{prop:support} affect these extrema. Both values are finite. The maximum at infinity is independent of \(f\). Each rate can be approached with the gap condition at all sufficiently large lengths.
\end{main}

\begin{example}\label{ex:diag}
For \(T=\diag(1,p)\) and \(0\le R\le\log2\), let \(H_2(u)=H(1-u,u)\) and choose \(u_R\in[0,1/2]\) with \(H_2(u_R)=R\). The two answers are
\[
 C_p=u_R\log p,\qquad
 C_\infty=(1-u)\log p+\tfrac12 H_2(u),\quad
 u=\max\{u_R,1/(1+p^2)\}.
\]
Indeed contractions on both sides can only decrease ordered singular values or absolute Smith factors. The matrix itself as pairing attains equality. The real maximum follows by differentiation. Even here the two optimizing lists can differ.
\end{example}

\begin{main}[Comparison across places]\label{thm:B}
For any \(R^*\in\K(T)\) with \(R^*\ge R\),
\[
 \sum_p C_p(R)+\tfrac12\max_e R^*_e
       \le C_\infty(R)\le\log\norm{T}_F .
\]
For a weighted demand replace \(C_p(R), C_\infty(R)\) by \(C_p(\theta,a), C_\infty(\theta,a)\), and take any \(R^*\in\K(T)\) with \(\theta\cdot R^*\ge a\).
\end{main}
The proof compares prices at \emph{one common list} before optimizing. Each place can use its own substitute. Section~\ref{sec:joint} treats the additional constraint of a single substitute.

\begin{main}[A separation on four sites]\label{thm:C}
For every prime \(p\) there is an integral tensor \(V\) on four sites of dimension four and a maximal feasible demand on the four singleton cuts and \(AB\mid CD\) with the following properties. Choose any nonempty subset of the five cuts that can be oriented as disjoint measured groups of whole sites, allowing a passive remainder. In units of \(C_p/\log p\), the bounds and values are
\[
\begin{array}{lccc}
\toprule
 &\text{Inherited demands}&\text{Best feasible demands}&\text{Full tree}\\
\midrule
 p=2 &\le 3/8&3/4&1\\
 p\text{ odd}&\le 1/8&1/4&1/3\\
\bottomrule
\end{array}
\]
The demands in this table are joint. The middle column of numbers is the maximum over groups and demands. The first is a uniform upper bound. Splitting the sites into their tensor factors before regrouping can recover the full value.
\end{main}

\subsection{Prior results and plan}
Vrana and Zuiddam \cite[Theorem~6.8, Corollary~6.12]{VZ} prove spectrality for the functional in \eqref{eq:E} at arbitrary order. We use in particular
\begin{equation}\label{eq:spectral}
 E^\theta(T\bo S)=E^\theta(T)+E^\theta(S),\qquad
 \exp E^\theta\Big(\sum_j Y_j\Big)\le
      \sum_{j:Y_j\ne0}\prod_e r_e(Y_j)^{\theta_e}.
\end{equation}
The latter follows by folding a direct sum and using the weighted rank bound. For the distinction between upper and lower quantum functionals in higher order, see Botero et al.~\cite[Theorem~3.1]{Laminar}. The earlier \cite[Theorem~3.5]{CVZ} gives the submultiplicative inequality. For two sites these facts also follow from matrix rank. In particular \(\K(T_N)=N\K(T)\).

Yan and Gan \cite[Theorems~1.1--1.2, Lemma~4.1]{Slice} give the local region product and approximation results for singleton legs. A star with passive center belongs to that setting. We use their product law at a vertex while fixing all its neighbors. The passage to simultaneous changes on both color classes occupies Section~\ref{sec:product}. Individual wire changes can miss a strict improvement. The resulting product law holds for entropy-regularized prices, and gives the precise lists on which the linear prices can be multiplied.

At infinity Yan and Gan \cite[Appendix~B]{Helpers} already give the Hilbert formula on \emph{all} trees, its spectral properties and the positive-order Schur limit. Their independent-threshold envelope also gives the numerical dual curve used here. Their Theorem~2.1 and Remark~2.4 concern distance squared to sums with a common total rank budget across the cuts separating two terminals. Those sums may be nonsymmetric. Our distance problem tests an entropy deficit of the substitute itself, with the prescribed cuts and possibly different exponential budgets. For instance, no pair of terminals separates three distinct pendant edges. Sections~\ref{sec:support}--\ref{sec:oper} pass from an arbitrary deficient substitute to an exact sum of low-rank tensors and use ordered projections to control the error. We construct integral witnesses by grouping words by type. Section~\ref{sec:example} proves the separation, Section~\ref{sec:height} proves the height bound, and the appendix quantifies the cost of staying over \(\Q_p\).

\section{Presentations and entropy regularization}\label{sec:soft}
We use a common sign convention so that at either place the linear part of the objective is an infimum. The notation is
\[
 \begin{array}{c|cccc}
 &w(T)&z(D)& h(T,x)&\kappa_e\\
 \hline
 p&\log\max_i|T_i|_p&-b_p(D)&-\price_p(T,x)&0\\
 \infty&\log\norm T_F&s(D)&h_\infty^f(T,x)&\one_{e=f}/2 .
 \end{array}
\]
Thus \(|p|_p=p^{-1}\), both lists \(z\) decrease, and \(w(0)=-\infty\). At a prime the data may for now lie in \(\pbar\). For positive \(c\) set
\[
 \ell_c(z)=c\log\sum_i e^{z_i/c},\qquad J_c(M)=\ell_c(z(M)).
\]
For a rectangular matrix use its nonzero factors. Write \(\norm{\cdot}_{\max}\) for the maximum absolute entry norm at a prime. At infinity \(J_c\) is the log of the Schatten \(1/c\) expression, including for \(1/c<1\). The cost for \(t\in(0,\infty)^\ee\) is
\begin{equation}\label{eq:L}
 L(T,t)=\inf\sum_e J_{t_e+\kappa_e}(D_e),
\end{equation}
with the corresponding core conditions. Write \(L_p,L_\infty\) when needed.

\subsection{Changing coordinates and reducing dimensions}
The image of a flattening on a subtree side lies in the physical space of its top vertex tensored with the images on its child sides. Indeed the individual image conditions on the child factors intersect in this product, as is seen by extending bases. Choosing bases recursively gives a minimal presentation with identity pairings. On opening a minimal edge, the two half maps from the dual end spaces into the physical sides are injective with precisely the flattening images, by the rank of their contraction. Hence all minimal presentations are related by independent end changes \(g_i\), acting on the cores and taking
\begin{equation}\label{eq:gauge}
 D_e\longmapsto g_i^{-\tr}D_e g_j^{-1},\qquad e=ij .
\end{equation}
To see uniqueness after matching the half maps, expand each in the child images using the invertible pairings. The coefficients fix the cores, and injectivity on both sides fixes each pairing from the flattening. Ranks multiply under \(\bo\).

A rooted presentation has instead a root vector \(A_o\in P_o\otimes\bigotimes_{u\text{ child of }o}E_{e(u)}\) and at each nonroot vertex a map
\[
 A_v:E_{e(v)}\longrightarrow P_v\otimes
          \bigotimes_{u\text{ child of }v}E_{e(u)},
\]
where \(e(v)\) is the parent edge. Its indices are composed without conjugation. Call \(E_e\) a wire. We shall need the following comparison even for wires larger than the cut ranks.

\begin{lemma}\label{lem:compression}
Root at an endpoint \(o\) of \(f\) at infinity, or anywhere at a prime. Then
\begin{align}
 L(T,t)&=\inf\left(w(A_o)+\sum_{v\ne o}J_{t_{e(v)}}(A_v)\right),\label{eq:rooted}\\
 h(T,x)&\le w(A_o)+\sum_{v\ne o}x_{e(v)}\cdot z(A_v).\label{eq:rootlinear}
\end{align}
In \eqref{eq:rootlinear} use just the first \(r_{e(v)}\) entries. Redundant wires are permitted in both formulas. For integral \(T\), \(\price_p(T,x)\ge0\) for every \(x\), and at both places \(h(T,x)\le w(T)\).
\end{lemma}
\begin{proof}
Multiplication by contractions cannot increase any ordered absolute Smith factor. Indeed the \(j\)-th factor is the least maximum-entry error of a rank \(<j\) approximation. Smith truncation gives one inequality. In Smith coordinates a maximum-norm-one vector on the first \(j\) coordinates killed by a proposed approximation gives the other. The Hilbert analogue follows in singular coordinates. If a wire dimension exceeds its cut rank, a half map has a kernel. Make a basis vector lie in that kernel by a unitary or a unimodular change, using the contragredient on the other side. At a prime one works in a finite extension containing the entries and extends a primitive vector to a lattice basis. Delete the corresponding index at both ends. The contraction is unchanged and the restrictions and projections only decrease the factors. Repeat to reach minimal dimensions. For data over \(\Q_p\), the kernel vector, its primitive normalization and the lattice basis extension can all be taken over \(\Q_p\), so compression preserves this field.

At a prime absorb each pairing into its child map to get the upper bound on the rooted infimum. Conversely, with minimal dimensions every nonroot map is injective. Factor it by Smith decomposition as an integral map times a square invertible factor with exactly the listed absolute factors. Restore the square factors to the edges, transposing as appropriate. Divide the root by a largest entry and transfer that scalar to one incident pairing. This proves both formulas. Taking bases of the intersections of the subtree images with the standard lattices gives integral inclusions. These intersections are saturated, so the frames have integral left inverses. The root vector therefore has log size \(w(T)\).

At infinity we use
\[
 J_{c+d}(M)=\min_{M=AB^\tr}\{J_c(A)+J_d(B)\},\qquad c,d>0 .
\]
Exterior operator norms bound each log singular prefix of the product by the sum of the two prefixes. Weak majorization followed by scalar H\"older gives the inequality, and splitting the singular values in proportions \(c:d\) gives equality. Split \(D_f\) this way with \(c=1/2\), \(d=t_f\), absorbing the halves at its endpoints. All remaining pairings go into child inputs. Conversely reshape the root vector as a map with input at \(f\) and factor every map into an isometry and a square factor by polar decomposition. The two square factors on \(f\) combine by the displayed inequality. For \eqref{eq:rootlinear} use the prefix bound with decreasing \(x_f\) and
\[
 x_f\cdot s(A_o^{\rm reshaped})+\tfrac12 H(x_f)\le \log\norm{A_o}_F .
\]
Orthonormal subtree bases give isometric maps and a root of Frobenius norm \(\norm T_F\), completing the proof.
\end{proof}

\subsection{The optimizing lists}
\begin{lemma}\label{lem:gibbs}
For \(t>0\),
\begin{equation}\label{eq:gibbs}
 L(T,t)=\max_x\{h(T,x)+t\cdot\HH(x)\}.
\end{equation}
There is a unique maximizing tuple \(q=q(T,t)\). Along every minimizing sequence of presentations in \eqref{eq:L}, the lists
\[
  \pi_{e,i}=\frac{\exp(z_i(D_e)/(t_e+\kappa_e))}
                 {\sum_j\exp(z_j(D_e)/(t_e+\kappa_e))}
\]
converge to \(q_e\).
\end{lemma}
\begin{proof}
For each pairing take its prefixes \(P_k=\sum_{j\le k} z_j\). The closed coordinatewise upper hull of all such arrays is convex. At a prime join two presentations by factoring the changes \eqref{eq:gauge} into unimodular, diagonal and unimodular matrices. Incorporate the first units into the starting frames and drop the final ones. Interpolate diagonal valuations at rational times, extending the field as needed. Core integrality is a set of affine inequalities in the valuations. Each \(P_k\) is the log maximum absolute \(k\)-minor, hence a maximum of affine functions since entire rows and columns scale. Take closures.

At infinity drop final orthogonal transformations and interpolate the remaining positive matrices by real powers. Every core as a map now moves by left and right exponential multipliers with symmetric generators. The same holds for each exterior power of a pairing. The three-lines theorem applied to matrix coefficients gives convex log operator norm along the path, since imaginary powers are unitary. Thus contractivity persists and all prefixes are convex. This also works over \(\C\) with Hermitian generators.

Pair the prefixes with \(x_{e,k}-x_{e,k+1}\ge0\), taking the last extra coordinate zero. In this expression \(h\) is the infimum of the linear term plus \(\kappa\cdot\HH(x)\). Use Sion's theorem \cite{Sion} with the compact convex product of ordered simplices for \(x\) and the convex prefix hull. The continuous payoff is affine in the prefixes and concave in \(x\). Explicitly, for a level strictly above the maximum of infima, compactness gives finitely many prefix arrays whose strict sublevel sets cover the list space. The vectors of payoffs against these arrays, enlarged downwards, form a closed convex set by compactness and concavity. Separating the constant level vector gives nonnegative weights summing to one whose weighted payoff is everywhere below that level. The weighted array belongs to the prefix hull, proving the minimax exchange. Maximizing first gives \(\sum_e\ell_{t_e+\kappa_e}(z_e)\) on actual arrays by Gibbs' identity. The maximized payoff is continuous and nondecreasing in each prefix, so its infimum on the hull is unchanged. This proves \eqref{eq:gibbs}. The maximum is bounded above since \(h\le w(T)\). It is bounded below by evaluating at the first-letter point masses. At a prime the product of largest absolute factors bounds the maximum entry of \(T\). At infinity it bounds the operator norm of the flattening at \(f\), by composing the contractive cores out from \(f\) on both sides. Strict concavity and upper semicontinuity give a unique maximizer. Finally
\[
 \sum_e(t_e+\kappa_e)\KL(q_e\Vert\pi_e)
        \le \sum_e J_{t_e+\kappa_e}(D_e)-L(T,t)
\]
by evaluating the payoff at \(q\). This implies the asserted convergence.
\end{proof}

\section{Products across a branching tree}\label{sec:product}
\begin{proposition}\label{prop:product}
At either place, for tensors on the same tree and \(t>0\),
\begin{align}
 L(T\bo S,t)&=L(T,t)+L(S,t),\label{eq:product}\\
 q_e(T\bo S,t)&=(q_e(T,t)\otimes q_e(S,t))^\downarrow .\label{eq:q}
\end{align}
Here \(\downarrow\) sorts in decreasing order. The values of \(h\) at these three optimizing tuples satisfy the same addition law as \(L\).
\end{proposition}

\subsection{The vertex input at a prime}\label{sec:vertex}
For a nonzero tensor \(A\) with active legs \(i=1,\ldots,m\), \(m\ge1\), and a passive leg \(0\) (possibly one-dimensional), define
\[
 B_t(A)=\inf\left\{\sum_{i=1}^m J_{t_i}(M_i):
      A=(I\otimes\bigotimes_{i=1}^m M_i)C,\quad C\text{ integral}\right\},
\]
with square invertible matrices over \(\pbar\).
\begin{lemma}[Singleton input]\label{lem:singleton}
For \(A,A'\) over \(\pbar\) with the same number of legs,
\[
 B_t(A\bo A')=B_t(A)+B_t(A').
\]
\end{lemma}
\begin{proof}
We give the identification with \cite{Slice} and detail the field issue. Write \(\mathcal R(A)\) for the intersection, over all integral invertible product basis changes, of the following regions. A point \((u,c)\) is admitted if there is a probability law on the nonzero entries in that basis with marginal entropies at least \(u_i\) and mean entry valuation at most \(c\). Here \(c\) is in valuation units. By \cite[Proposition~2.1, Corollary~2.2 and \S4.2]{Slice},
\begin{equation}\label{eq:singleton}
 B_t(A)=\sup_{(u,c)\in\mathcal R(A)}
            \left\{\sum_{i=1}^m t_i u_i-(\log p)c\right\}.
\end{equation}
In detail, take direction \((0,t_i/\sum_j t_j)\) and price \((\log p)/\sum_j t_j\) in their support formula and multiply by \(\sum_j t_j\). Their increasing potentials are precisely the elementary-divisor valuations of the column lattices containing \(A\) in their tensor product, with real potentials approximated within the rational feasibility polyhedron of a fixed frame. The prefix minimax of Lemma~\ref{lem:gibbs} now gives \(J_{t_i}\) on the active legs and the largest log absolute factor on leg \(0\). For \(M_0=c_0 U\), with \(c_0\) a largest entry, absorb the integral \(U\) into \(C\) and move \(c_0\) to one active leg. Conversely use \(M_0=I\).

Negative entry valuations cause no change in the argument. Scaling by \(p^k\) translates \(c\) by \(k\) and \(B_t\) by \(-k\log p\). The passive entropy coefficient is zero, so its Gibbs maximum is the largest log absolute factor. A trivial passive leg can be dropped when at least two active legs remain. With a single active leg and trivial passive leg the formula is simply \(B_t(A)=\log\norm A_{\max}\), by squeezing the unused directions in the infimum.

For base-field inputs the lemma follows from the region product theorem \cite[Theorem~1.1]{Slice}. Its opening convention in \S1.1 is \(\Q_p\) for the tensor. A frozen neighbor in our application can already have algebraic coefficients. Here is why the proof gives the same result for these inputs.

\begin{enumerate}
\item The potential duality, common-target argument and compression in \cite[\S2]{Slice} work over \(K=\pbar\). The inequalities use valuations of coefficients as parameters. Compression uses a saturated image basis with a unit minor over any finite extension containing the coefficients. In the attainment step of their \S2.3 the coarsened ultrapower contains the diagonal \(K\), and polynomial evaluation commutes with reduction there. The transfer back of finite valuation bounds and unit determinants is over \(K\), so it allows the entries of either input. Use the same ultrapower for both.
\item More explicitly, for \((u,c)\in\mathcal R(A)\) and any small \(\eta>0\), their Lemma~2.3 gives after compression an integral change of basis and diagonal scales with increasing valuations \(a_i\) in the enlarged valued field. The rescaled tensor is integral. Its reduction is balanced along the flags of positive decreasing marginals \(m_i\), with the same ties as \(a_i\). This means those marginals can be realized on its support after every invertible block lower triangular change preserving the tails of large potentials, with blocks at ties. Moreover
\[
 H(m_i)>u_i-\eta/8,\qquad \sum_i m_i\cdot a_i<c+\eta/8 .
\]
These inequalities follow by proximity to the common majorization target's permutahedra and continuity of entropy. Their Lemma~3.1 and Corollary~3.2 are statements over the algebraically closed residue field. The prefix-minor tests there use \(Nm_i(j)+O(1)\) copies of each letter, including the bounded exceptional positions (compare \cite[Lemma~2.1]{Barez}).
\item Consequently the paired assertion of \cite[Lemma~4.1, pp.~16--17]{Slice} applies with the two inputs over \(K\). For clarity, keep on each leg the words of total potential at most \(Nm_i\cdot a_i+O(1)\), separately for each input, with constants large enough for those tests. Division by the scales loses at most the sum of the two budgets plus \(N\eta/4+O(1)\). An error of valuation at least \(N(c+c'+\eta)\) disappears on reduction. Here a slice cover places the tensor in the sum of subspaces with one leg at a time restricted to a prescribed subspace. Compression first projects to the individual leg supports with integral left inverses. Restriction to the word sets and invertible diagonal changes do not increase covering dimensions. Reduction preserves the cover bound, since in integral unimodular bases adapted to the covering subspaces the coefficients outside the corresponding coordinate slices vanish. Such bases exist also in the enlarged valued field by pivoting on a maximal absolute minor. The two independent symmetric groups preserve the residual tensor. The invariant-cover argument of their Corollary~3.2 gives an invariant cover of dimension at most \((m+1)r_i\) on each leg originally covered in dimension \(r_i\), counting the passive leg. On a leg detected by the product test, first contract the bounded exceptional positions. The fixed-count restrictions and column alternations for the two separate factors commute across factors and give a nonzero multiple of the product of the two alternating vectors. The two independent tableau orbits span the tensor product of the two detected spaces, of dimension at least the product of the two bounds of their Lemma~3.1. This holds even for a mixed covering subspace. Thus some covering dimension is at least \(\exp N(u_i+u_i'-\eta)\) for all large \(N\).
\item If the sum point were missing in a grouped integral basis, compactness of its supported simplex would give a \(\rho>0\) such that every law of cost at most \(c+c'+2\rho\) misses some \(u_i+u_i'\) by at least \(2\rho\). Keep entry types of cost at most \(c+c'+2\eta\), where \(0<\eta<\rho\), in the powered basis. The discarded part has valuation at least \(N(c+c'+2\eta)\). Assign each retained type to a deficient leg. Since its entropy is nonnegative, that leg satisfies \(u_i+u_i^\prime\ge 2\rho>0\). Its span there has dimension at most \(\exp N(u_i+u_i'-2\rho)\) by counting words. Polynomially many types contradict the paired assertion. This proves \(\mathcal R(A)+\mathcal R(A')\subseteq\mathcal R(A\bo A')\).
\end{enumerate}
The last inclusion and \eqref{eq:singleton} suffice for the lower bound. Product factorizations give the upper bound directly. This argument uses no retraction of an approximation to \(\Q_p\).
\end{proof}

\subsection{Changing both ends}
Bipartition the vertices into black and white. At a vertex \(v\) attach all incident pairings to the core, obtaining \(A_v\) on the opposite dual spaces with the physical leg passive. With all other vertices frozen, the best possible incident cost is \(B_{t|v}(A_v)\), since changing the ends at \(v\) realizes precisely those factorizations. Its difference from the current incident sum, taken as current minus best, is the \emph{vertex excess}. It is nonnegative and at most the global excess. By Lemma~\ref{lem:singleton} and the Smith factors of a tensor product, the excesses add on product presentations. Changes at vertices of one color are independent. We next show why testing the two colors suffices even in a limit.

Compare a presentation to a competitor as in Lemma~\ref{lem:gibbs}, interpolating the black changes at time \(s\) and the white at time \(u\). Use the black index as row index on each edge. On the rational square \(0\le s,u\le1\) all cores remain integral. After the initial units, the \(k\)-th prefix on an edge is
\begin{equation}\label{eq:minor}
 P_k(s,u)=\max_{|I|=|J|=k}
   \left(\log|\det D_{I,J}|_p+s\sum_{i\in I}a_i+u\sum_{j\in J}b_j\right),
\end{equation}
where \(a,b\) are log absolute row and column velocities. A zero minor contributes \(-\infty\). This extends the lists \(z_k=P_k-P_{k-1}\) continuously to the square, with \(P_0=0\). The sum \(F(s,u)\) of the edge costs is convex, by convexity of the prefixes and the Gibbs maximum over decreasing lists.

\begin{figure}[b]
\centering
\includegraphics[width=.91\linewidth]{figures/edge-square.pdf}
\caption{A change of core coordinates acts inversely on the pairing. With one color fixed the changes at vertices of the other color are independent. The diagonal improvement on the right agrees to first order with the sum of the two axis improvements, even at a tie of Smith factors.}
\label{fig:square}
\end{figure}

\begin{lemma}[Mixed difference]\label{lem:mixed}
On one edge of rank \(r\), let the log displacements of rows and columns have absolute values at most \(\eta\). Write \(\Delta\) for the value after both changes plus the initial value minus the two singly changed values. Then
\[
                    |\Delta\ell_t(z)|\le C_r\eta^2/t.
\]
\end{lemma}
\begin{proof}
For the first variation at a split norm the leading exterior line at a strict gap and the grouping of ties occur in Ben-Bassat \cite[Lemma~4.1, (4.2)]{BB}, following Haiden, Katzarkov, Kontsevich and Pandit \cite[Lemmas~6.27--6.28]{HKKP} on quiver potentials. We need an estimate uniform as gaps close.

For \(k<r\) write \(g_k=z_k-z_{k+1}\) at the initial corner. When \(g_k>0\), divide \(\bigwedge^k D\) by the product of its first \(k\) Smith entries. Its Smith expansion is \(uv^\tr+E\), where \(\norm u_{\max}=\norm v_{\max}=1\) and \(\norm E_{\max}\le e^{-g_k}\). Indeed just one exterior diagonal entry leads, and the exterior unit matrices are unimodular. If \(g_k>4k\eta\), at all four corners the rank-one term has norm at least \(e^{-2k\eta}\), whereas the remainder has norm at most \(e^{-g_k+2k\eta}\). The ultrametric inequality splits \(P_k\) into a constant and one maximum from each side. Thus \(\Delta P_k=0\). Otherwise \(|\Delta P_k|\le2k\eta\), by varying just the rows twice. The determinant prefix is affine.

Every corner list differs from the initial one by \(O_r(\eta)\) by \eqref{eq:minor}. The gradient of \(\ell_t\) at the initial list is its Gibbs law \(\pi\), and the Hessian \((\diag\pi-\pi\pi^\tr)/t\) has norm at most \(1/t\). Taylor's formula and summation by parts give
\[
 \Delta\ell_t=\sum_{k<r}(\pi_k-\pi_{k+1})\Delta P_k+O_r(\eta^2/t).
\]
In each surviving term \(\pi_k-\pi_{k+1}\le g_k/t\le4k\eta/t\). This proves the bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:product} at a prime]
First normalize a minimizing sequence for each factor. The sum of the largest logs of the pairings is at least \(w(T)\) by contraction and is bounded above by the cost. Opposite scalar changes on two ends at the same vertex leave its core fixed. By connectivity transfer all largest logs to one edge, making the others zero. All entries of pairings, cores and half maps are now bounded.

At an edge write the fixed flattening as \(H D_e K^\tr\) and choose a fixed nonsingular \(r_e\)-rowed minor. Its determinant is the product of the determinants of \(D_e\) and the corresponding square row restrictions of \(H,K\). Each is bounded above in absolute value, hence also bounded away from zero. Cofactors bound the inverses on these rows. Comparing the half maps with those of any fixed competitor therefore bounds the end changes and their inverses. These arguments apply also to the products of the two normalized sequences, whose entries and partial contractions stay bounded.

Their costs tend to \(L(T,t)+L(S,t)\). The sum \(\epsilon_j\) of their vertex excesses tends to zero. Suppose a fixed competitor beats the limiting cost. For all large \(j\) its improvement exceeds some fixed \(\delta>0\). In the comparison square of Figure~\ref{fig:square}, the row and column velocities are uniformly bounded by the preceding inverse bounds. At a rational step \(s>0\) the two axis costs can together fall by at most \(\epsilon_j\). By Lemma~\ref{lem:mixed} and diagonal convexity,
\[
 F_j(0,0)-\epsilon_j-Cs^2\le F_j(s,s)\le F_j(0,0)-s\delta
\]
with \(C\) independent of \(j\). First take \(s\) small and then \(j\) large, a contradiction. This proves \eqref{eq:product} without a convergence assumption on the frames.
\end{proof}

\subsection{The Hilbert input and the lists}
For clarity we record the precise conversion of \cite[Definition~B.1, Theorem~B.2 and Lemma~B.3]{Helpers}. Put \(s_0=\sum_e t_e\), \(\theta=t/s_0\), \(\tau=1/(2s_0)\). Their parameter called \(t\) is \(\tau\), so their nonroot Schatten exponents \(2\tau/\theta_e\) are \(1/t_e\). Their \(N_{\T,\theta,\tau}\) is the exponential of \eqref{eq:rooted} over complex spaces. It is root independent and multiplicative, and their spectral point is its \(2\alpha\)-th power for \(\alpha=\tau/(1+\tau)\).

For real data the real and complex minima agree. Indeed in the real rooted formula one can normalize each nonroot cost factor to one by scalar changes toward the root. Compactness gives a minimum since the root norm stays bounded and evaluation is continuous. All maps remain injective by minimal ranks. Changes on a rooted wire are a right factor on the child and its inverse on the corresponding parent output. Along Hermitian exponential changes the log objective is convex by the exterior three-lines argument of Lemma~\ref{lem:gibbs}, also at the root. The derivative of \(\log\norm A_s\), for a Schatten exponent \(s>0\), under right multiplication by \(\exp(uH)\) is
\[
 \frac{\operatorname{Tr}(H(A^*A)^{s/2})}{\operatorname{Tr}((A^*A)^{s/2})}
 \quad\text{at }u=0 ,
\]
and similarly with \(AA^*\) for left multiplication, by differentiation on the positive definite input Gram matrix. At the real minimum, real symmetric generators give zero total derivative. The purely imaginary skew-symmetric parts of Hermitian generators pair to zero with real symmetric matrices. Thus the minimum holds against all complex changes by convexity and polar decomposition. This also shows equality for any choice of root.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:product}]
The cited Hilbert product gives \eqref{eq:product} at infinity. At either place, tensoring minimizing presentations now gives a minimizing sequence. The Gibbs laws are the sorted products of the individual laws. Lemma~\ref{lem:gibbs} proves \eqref{eq:q}, and subtracting the additive entropies in \eqref{eq:gibbs} proves the assertion about \(h\).
\end{proof}

Converting the Schur moment of \cite[Lemma~B.3]{Helpers} to nats and using homogeneity gives
\begin{equation}\label{eq:moment}
 L_\infty(T,t)=\lim_{n\to\infty}\frac1{2n}
  \log\sum_{\boldsymbol\lambda}
   e^{2nt\cdot\HH(\boldsymbol\lambda/n)}\norm{Z_{\boldsymbol\lambda}(T)}_F^2 .
\end{equation}
In particular orthogonality gives
\begin{equation}\label{eq:momentupper}
 L_\infty(T,\tau\theta)\le \log\norm T_F+\tau E^\theta(T)\qquad(\theta>0,\ \tau>0).
\end{equation}
For unit input their independent-threshold envelope \(U_R\), converted to nats, has cost \(-2U_R\). Dividing their (B.3) by \(2\tau\) with the parameter conversion above gives \(L_\infty(T,t)=\sup_R(U_R+t\cdot R)\). The ordered scaling expression there is a decreasing, upper semicontinuous concave function of \(R\), by mixing admissible laws in each threshold minimum and then taking infima. Closed concave duality recovers \(U_R=\inf_{t>0}(L_\infty-t\cdot R)\) on feasible nonnegative thresholds. A scalar multiple of the input adds its log absolute scale. The conversion from this numerical dual to distance against the substitutes of \eqref{eq:loss} will use the next two sections.

\begin{example}[Sorting a prescribed list]\label{ex:sorting}
For one cut let the valuations be \((0,1,3)\) and \(x=(3/5,1/4,3/20)\). By the ideal inequality in Lemma~\ref{lem:compression} the price is read directly on the matrix. At two copies \(9/100\) on a cost-three word trades with \(1/16\) on a cost-two word. Thus the price on the sorted square of \(x\) is \(11/400\) valuation units below twice the one-copy price. Equation~\eqref{eq:q} singles out the optimizing laws for a common \(t\).
\end{example}

\section{Matched supports and exact deletion}\label{sec:support}
Choose a minimal presentation of a nonzero rational tensor \(Y\) over \(\Q\). A paired frame consists of dual bases at the two ends of each edge under its pairing, so that all pairing matrices are identities. We test all such frames over \(\C\). At a vertex the support consists of the end-label tuples whose physical coefficient vector is nonzero. For a list \(m\) write \(m\preceq x\) if \(m^\downarrow\) has all prefix sums bounded by those of \(x^\downarrow\), with equal totals.

Define \(\D(Y)\) to be the set of tuples of decreasing probability lists with the following property. In every paired frame one can put a probability law on the support of each core so that the marginals at the ends of each edge \(e\) agree, and their common value \(m_e\) satisfies \(m_e\preceq x_e\). The laws may depend on the frame.

\begin{proposition}\label{prop:support}
The set \(\D(Y)\) is a rational polytope and equals the finite domain of \(h\) at either place. Moreover
\begin{equation}\label{eq:domain}
 E^\theta(Y)=\max_{x\in\D(Y)}\theta\cdot\HH(x),\qquad
 \K(Y)=\{R:\HH(x)\ge R\text{ for some }x\in\D(Y)\}.
\end{equation}
If a rational tuple lies outside \(\D(Y)\), there is a failing paired frame over \(\Q\).
\end{proposition}
\begin{proof}
\emph{Separation in one frame.}
Only finitely many support patterns occur. Each gives rational linear constraints with auxiliary probabilities, since majorization uses subset inequalities. This proves polyhedrality. Give the end labels real weights \(a_i\) at each end \(i\), and let \(M_v\) be the maximum sum of incident weights on the support of \(C_v\). The test in this frame is equivalent to
\begin{equation}\label{eq:flags}
 \sum_v M_v\ \ge\ \sum_{e=ij}x_e\cdot(a_i+a_j)^\uparrow
       \quad\text{for every choice of weights}.
\end{equation}
Indeed the left side maximizes the linear form over the product of the vertex marginal polytopes. The right side minimizes it over the product of the edge permutahedra, each duplicated on its two ends. Intersection is equivalent to all the inequalities by separation. A strict failure persists for integer weights by approximation and scaling.

\emph{The invariant test.}
For rational \(x\) take \(n\) with \(\lambda_e=nx_e\) integral. For the product of the general linear groups on all ends consider the vector
\begin{equation}\label{eq:decorated}
 \bigotimes_v C_v^{\otimes n}\ \otimes\
 \bigotimes_e\ \bigotimes_{\text{columns }c\text{ of }\lambda_e}
                       \bigwedge^{|c|}D_e .
\end{equation}
An exterior pairing is viewed here as a tensor in the two dual exterior spaces. The action is the natural one on cores and \eqref{eq:gauge} on pairings. Compare the use of exterior powers for flags in \cite[proof of Lemma~3.1]{Slice}.

Test a one-parameter subgroup by its increasing weight filtrations. Opposite ends admit paired bases splitting both filtrations. In fact transport the annihilator flag of one to the other and split the two flags simultaneously by lifting bases in the successive intersection quotients. In the dual basis the original opposite flag is split. The largest weight occurring in a vector is the least level containing it in the increasing filtration, so this calculation needs only adapted bases, also on tensor, dual and exterior powers. In paired bases the largest weight for the \(j\)-th exterior pairing is minus the sum of the \(j\) smallest paired weights. Consequently the largest weight of \eqref{eq:decorated} is \(n\) times the slack of \eqref{eq:flags}. Conversely integer weights in any paired frame define a one-parameter subgroup.

By the affine Hilbert--Mumford criterion \cite[introduction]{Kempf}, reversing signs if necessary, all these largest weights are nonnegative precisely when a homogeneous invariant of positive degree is nonzero at the vector. For a failure, Kempf's rationality theorem \cite[\S4, Theorem~7(c)]{Kempf} gives a rational destabilizing subgroup. The group is split and the representation defined over the perfect field \(\Q\), the vector is rational, and the sum of squares of the cocharacter weights gives an invariant rational length squared. Splitting the resulting flags over \(\Q\) proves the rational-frame assertion.

For \(x\in\D(Y)\) rational, the invariant can be taken integral. In fixed degree invariance is a system of rational linear equations, after clearing determinant powers in the group variables, and evaluation is rational. Clear coefficient denominators. For any integral-core presentation, the maximum norm of the transformed vector at \(p\) is at most
\(\exp(n\sum_e x_e\cdot z(D_e))\), by the exterior minor formula. A nonzero constant invariant value of degree \(d\) has absolute value at most this bound to power \(d\). At infinity every coordinate of every contractive core has absolute value at most one and every exterior entry is bounded by its operator norm. The same estimate holds with the sum of the absolute coefficients of the invariant as a fixed multiplier. Both infima are thus bounded below. Concavity extends this to every point of the polytope by its rational vertices.

Conversely a tuple outside the polytope fails in a rational frame even for real \(x\). Indeed the intersection over rational frames alone is a rational polytope too, and the two agree at all rational points. Use integer weights witnessing \eqref{eq:flags} strictly in the wrong direction. At a prime multiply each end coordinate by \(p^{-Na_i}\) entrywise, and each core by \(p^{NM_v+O(1)}\), choosing fixed extra powers to ensure integrality. Move compensating scalars onto incident pairings. The total linear log cost is
\[
 N\log p\left(\sum_v M_v-\sum_{e=ij}x_e\cdot(a_i+a_j)^\uparrow\right)+O(1).
\]
It tends to \(-\infty\). At infinity use factors \(\exp(Na_i)\) and \(\exp(-NM_v-O(1))\) to make all cores contractive. The same negative slack occurs without \(\log p\). This proves the domain assertion.

\emph{Passage to Schur labels.}
If \(Z_{\boldsymbol\lambda}(Y)\ne0\), insert the projectors on the wires in the powered presentation. To justify this, put the descendant operators to the left of the ancestor operators. Through an unchanged powered subtree map a permutation on its physical outputs passes to the same permutation on its input. Moving the rightmost ancestor operators inward first leaves every smaller subtree unchanged until its own operator is moved. In any paired frame expand a nonzero physical entry. A nonzero summand uses supported core tuples and pairs of words at each edge having identical counts, since the projector is a linear combination of permutations. By Young's rule \cite[Proposition~29, Theorem~33]{Young}, a type with nonzero \(\lambda_e\)-projection is majorized by \(\lambda_e/n\). In particular the partition fits the wire dimension. The \(n\) core tuples at each vertex give empirical laws proving \(\boldsymbol\lambda/n\in\D(Y)\).

In the reverse direction \(x\in\D(Y)\) gives, by \eqref{eq:gibbs} and \eqref{eq:momentupper},
\[
 h_\infty^f(Y,x)+\tau\theta\cdot\HH(x)
   \le L_\infty(Y,\tau\theta)\le w(Y)+\tau E^\theta(Y).
\]
Divide by \(\tau\) and send it to infinity. Positive weights suffice by continuity, since the entropies are uniformly bounded. This proves the first equality in \eqref{eq:domain}. The downward closure of \(\HH(\D(Y))\) is closed and convex by compactness and concavity. Separation proves the second equality.
\end{proof}

\begin{corollary}[Deletion cover]\label{cor:cover}
Let \(Y\) be rational and \(s_e\ge0\) integers. If \((\log(s_e+1))_e\notin\K(Y)\), then
\[
                  Y=\sum_e Y_e,\qquad r_e(Y_e)\le s_e ,
\]
with rational \(Y_e\).
\end{corollary}
\begin{proof}
The assertion is immediate for zero or if a budget reaches the corresponding rank. Otherwise take \(x_e\) uniform on \(s_e+1\) letters, padded by zeros. By \eqref{eq:domain} this tuple fails, so choose a rational frame and integer weights violating \eqref{eq:flags}. On edge \(e=ij\) delete the \(s_e\) least labels in order of \(a_i+a_j\), resolving ties arbitrarily. A surviving labeling has weight on that edge at least the average of the first \(s_e+1\) weights. Its total would thus exceed \(\sum_v M_v\), impossible for supported core tuples. The residual contraction is zero. Telescope the deletions one edge at a time. Each difference uses only the deleted labels on that edge and has the required rank.
\end{proof}
No norm bounds on the individual summands enter this conclusion.

\section{From prices to substitutes}\label{sec:oper}
We prove Theorem~\ref{thm:A}. Fix the place, and write \(M=\max_{x\in\B}h(T,x)\). By Proposition~\ref{prop:support} this is finite, and the maximum is attained. We need \(C_p=-M\) or \(C_\infty=M\), respectively.

\subsection{A common choice for every power}
In the joint and scalar cases respectively, closed concave duality gives
\begin{equation}\label{eq:dual}
 M=\inf_{t>0}(L(T,t)-t\cdot R)
 \quad\text{or}\quad
 M=\inf_{\tau>0}(L(T,\tau\theta)-\tau a).
\end{equation}
Indeed the downward closure of \((\HH(x),h(T,x))\) on the finite domain is closed and convex by compactness, upper semicontinuity and concavity. Separate \((R,M+\epsilon)\) from it. The normal is nonnegative and its last coordinate is positive by feasibility of \(R\). Normalize that coordinate and perturb zero entropy coefficients to positive ones using boundedness of entropy. The scalar proof projects first to \(\theta\cdot\HH\). The reverse inequalities follow from \eqref{eq:gibbs}. By \eqref{eq:product} and \(\K(T_N)=N\K(T)\), at the demand multiplied by \(N\) the powered maximum equals \(NM\).

For any \(\delta>0\) there is a single \(t>0\) such that \(q=q(T,t)\) has
\begin{equation}\label{eq:near}
 h(T,q)\ge M-\delta,\quad
 \begin{cases}
 \HH(q)\ge R-\delta\one &\text{in the joint case},\\
 \theta\cdot\HH(q)\ge a-\delta&\text{in the scalar case},
 \end{cases}
 \qquad h(T_N,q^{[N]})=Nh(T,q)
\end{equation}
for all \(N\), with \(q^{[N]}\) the edgewise sorted product laws. To see this, minimize \(L(T,t)-t\cdot(R-\delta\one)\) over \(t_e\ge\eta>0\). It is bounded below by \(M+\delta\sum t_e\), hence coercive. Its gradient is \(\HH(q)-R+\delta\one\). Indeed uniqueness and compactness imply continuity of the optimizing lists by taking limits in the maximum, and differences of \(L\) are bounded on either side by evaluation at the two optimizers. Each slack is nonnegative and can be positive only at the floor. Subtracting the inner product of \(t\) with the slacks loses at most \(\eta\sum_e(\log r_e+\delta)\). Take \(\eta\) small. The same argument minimizes in \(\tau\ge\eta\) with \(a-\delta\). Proposition~\ref{prop:product} gives the last equality.

\subsection{An obstruction for every substitute}\label{sec:ordered}
Fix an admissible sequence and \(0<\delta<\gamma/4\), and use \eqref{eq:near}. At length \(N\) write \(Y\) for the substitute, \(S=T_N\), and put
\[
 s_e=\left\lceil\exp(N(H(q_e)-\delta))\right\rceil-1,\qquad
 \rho_N=\sum_e\sum_{i\le\min(s_e,r_e^N)}q_{e,i}^{[N]} .
\]
If \(H(q_e)\le\delta\), then \(s_e=0\) and \(\log(s_e+1)=0\). The log budgets dominate \(N(R-2\delta\one)\) or have weighted sum at least \(N(a-2\delta)\). Hence they are outside \(\K(Y)\) by \eqref{eq:loss} and Corollary~\ref{cor:cover} applies. Also \(\rho_N\to0\). For each edge the mass of words of self-information below \(N(H(q_e)-\delta/2)\) tends to zero by the law of large numbers on the positive letters. Above this cutoff the selected words contribute at most \(e^{-N\delta/2}\).

Root at an endpoint of \(f\) at infinity and anywhere at the prime. Rerooting only exchanges some sides with their complements, preserving the Schur tests. Order the edges descendants first. On the physical descendant space at edge \(e\) project away the flattening image of the \emph{currently transformed} term \(Y_e\). All earlier operations are on one side or the other of this cut, so the dimension removed is at most \(s_e\). Take orthogonal projections \(P_e\) at infinity. At a prime choose a unimodular basis adapted to the saturated lattice in that image and use the coordinate projection there. Both \(P_e\) and \(I-P_e\) are contractions. The ordered product of the \(P_e\)'s kills \(Y\), since it kills each term at its own step. Commutation is unnecessary.

Replace \(P_e\) by \(B_e=P_e+\beta(I-P_e)\) and apply in the same order to \(S\), giving \(S'\). Use the full powered descendant spaces as wires in a rooted presentation, with \(S'\) at the root. Regrouping the factors identifies each wire with its physical vertex space times the child wires. Insert \(B_e^{-1}\) as the map there. This undoes the operations ancestor first and evaluates to \(S\). On the wire alone, at most \(s_e\) log factors of the inverse are positive.

At \(p\) use \(\beta=p^l\) for a precision \(l\). By telescoping, the product of the \(B_e\)'s differs from that of the \(P_e\)'s by operator norm at most \(p^{-l}\). Since \(S\) is integral and \(S-Y\) has norm at most \(p^{-l}\), \(w(S')\le-l\log p\). Each positive inverse log factor is \(l\log p\). By \eqref{eq:rootlinear} and \eqref{eq:near},
\begin{equation}\label{eq:primebound}
             Nh(T,q)\le -(1-\rho_N)l\log p.
\end{equation}
At infinity let \(D=\norm S_F\) and \(\epsilon=\norm{S-Y}_F\). The error cannot be zero by feasibility and \(\K(T_N)=N\K(T)\). For \(\epsilon\le D\) use \(\beta=\epsilon/D\). Telescoping gives \(\norm{S'}_F\le(1+|\ee|)\epsilon\), so
\[
 Nh(T,q)\le\log((1+|\ee|)\epsilon)+\rho_N\log(D/\epsilon).
\]
Since \(\log D=Nw(T)\), this gives
\[
 (1-\rho_N)\frac{\log\epsilon}{N}\ge h(T,q)-\rho_N w(T)-\frac{\log(1+|\ee|)}N .
\] For larger errors \(M\le w(T)\) suffices. Taking the indicated limits on the gap indices and then \(\delta\downarrow0\) proves \(C_p\le-M\) and \(C_\infty\ge M\).

\subsection{Witnesses and descent}\label{sec:witness}
Fix \(\epsilon>0\). Choose \(t\) in \eqref{eq:dual} within \(\epsilon\) of the infimum. Write \(t=s\phi\), \(s=\sum_e t_e\), and let \(b=\phi\cdot R\) in the joint case, \((\phi,b)=(\theta,a)\) in the scalar case. Fix a small \(\beta>0\). When \(R=0\) or \(a=0\) in the respective problems, only zero satisfies the loss test, since \(0\in\K(Y)\) for every nonzero \(Y\). The cutoffs below then retain the empty sum. Our retained terms will have weighted log rank at most \(N(b-\beta)+O(\log(N+1))\). By \eqref{eq:spectral} a sum of polynomially many such terms has \(E^\phi\le N(b-\beta/2)\) for large \(N\), giving a gap in either problem, for instance \(\gamma=\beta/3\).

\emph{Finite place.}
Take an integral-core presentation with cost at most \(L_p(T,t)+\epsilon\) over one fixed finite extension \(F/\Q_p\) of degree \(d\). Diagonalize the pairings by Smith units. In its \(N\)-th power group the words on each edge by empirical law \(y_e\) on the original alphabet. For each tuple of types the restricted network has wire dimensions at most \(\exp(NH(y_e))\) by the multinomial bound. Writing \(S_y\) for the contraction of the restricted network, we have
\[
 w(S_y)\le N\sum_e y_e\cdot z(D_e)\le N(L_p(T,t)+\epsilon-t\cdot\HH(y)).
\]
The first inequality uses integrality and the ultrametric norm, the second Gibbs' inequality, valid for unsorted laws too. Retain the tuples with \(\phi\cdot\HH(y)<b-\beta\). There are polynomially many tuples. The sum of the omitted ones has log size at most
\begin{equation}\label{eq:omitted}
                         N(M+2\epsilon+s\beta).
\end{equation}

Here the coefficients of a retained term need not be rational. Choose a \(\Z_p\)-basis of the integers of \(F\) starting with \(1\), possible since \(1\) is primitive. Extract the first field coordinate of each tensor entry. This fixes the rational total and increases log size by at most \(\log p\), by rounding a minimum valuation down to an integer. Each extracted term has a network over \(\Q_p\) with wire dimensions at most \(d\) times the previous ones. In fact compute a subtree coefficient toward the root, transmitting its field coordinates as an extra index of size \(d\). At a vertex multiply the child values with the local coefficient and output the corresponding coordinate, using the multiplication table of the field. At the root take the first coordinate. Multilinearity gives the asserted network, including for vertices with several children.

If \(-M>0\), choose \(\epsilon\) small and then \(s\beta\) small so that \eqref{eq:omitted} yields positive precision after the coordinate loss. Take
\[
 l=\left\lfloor\frac{-N(M+2\epsilon+s\beta)-\log p}{\log p}\right\rfloor .
\]
At each sufficiently large length approximate the finitely many entries of the retained \(\Q_p\)-networks by rationals so closely that their sum changes by norm at most \(p^{-l}\). This is possible by continuity of contraction. Approximating the cores keeps every wire dimension, hence every required rank bound. The rational sum is \(p\)-integral by congruence to \(S\). Multiply it by a nonzero multiple of its common denominator congruent to \(1\bmod p^l\), possible since that denominator is prime to \(p\). The result is integral, preserves precision and still has the required gap. For \(M=0\) use zero at precision zero.

\emph{Real place.}
Use the rational Schur terms \(Z_{\boldsymbol\lambda}(T)\) at length \(N\), retaining those with \(\phi\cdot\HH(\boldsymbol\lambda/N)<b-\beta\). For fixed one-copy dimensions there are polynomially many nonzero tuples. Each cut rank is at most
\((N+1)^{O(1)}\exp(NH(\lambda_e/N))\) by the dimension of the side isotypic space \cite[proof of Lemma~6.10]{VZ}. Orthogonality and \eqref{eq:moment} bound the log norm of the omitted sum by
\[
 N(L_\infty(T,t)-s(b-\beta)+o(1))
 \le N(M+\epsilon+s\beta+o(1)).
\]
In both constructions first take the limit with fixed choices, then let \(\epsilon\) and \(s\beta\) tend to zero between sequences. This proves the reverse inequalities and Theorem~\ref{thm:A}.

\input{joint}

\section{Five cuts versus one grouping}\label{sec:example}
We prove Theorem~\ref{thm:C}. We report prices and precisions in valuation units, writing \(\price_p/\log p\) and \(C_p/\log p\) explicitly when using the original symbols. Write \(v=v_p\) and put
\[
 u=(1/2,1/2),\quad m=(2/3,1/3),\quad b=\log2,\quad h_0=H(m),
 \qquad w^2=p,\quad d=v(2w)=\tfrac12 v(4p).
\]
The coefficient of the example depends on the prime being tested.

\subsection{Two consequences of the product formula}
For a tensor \(S\) write
\[
 \mathcal R_p(S)=\{(R,c):\exists x\in\D(S),\
           \HH(x)\ge R,\ \price_p(S,x)/\log p\le c\}.
\]
This region is closed and convex by the same argument as in \eqref{eq:dual}, and
\begin{equation}\label{eq:region}
       \mathcal R_p(S\bo S')=\mathcal R_p(S)+\mathcal R_p(S').
\end{equation}
Indeed the support number in direction \((t,-\log p)\) is \(L_p(S,t)\) for \(t>0\). These directions determine the region. One may take limits to include zero entries of \(t\) by boundedness of entropy, and then positive rescalings and limits to include zero cost weight, by the lower bound on prices and testing any fixed region point. All other directions are unbounded by monotonicity. The sum is closed since upper bounds on entropy and lower bounds on price force the summands of a convergent sum to stay bounded. Now apply Proposition~\ref{prop:product}. On stars this is the region law of \cite[Theorem~1.1]{Slice}.

At a maximum of a positive weighted sum of entropies, strict concavity on \(\D(S)\) gives a unique tuple of lists. The corresponding entropy vector is maximal in the coordinate order. For a product, maximal values in this direction add, and \eqref{eq:region} forces the two summands of a maximizing point each to be maximal in that direction. Thus the joint precision at the sum of the two maximizing vectors is the sum of their precisions. Interior demands need the full minimization in \eqref{eq:region}.

\subsection{Binary triples}
Use bit strings for standard basis tensors, and write
\[
 X=01+10,\quad D=00+p\,11,\quad W=100+010+001,\quad L=W+p\,111.
\]
Bronder \cite[Theorem~2.3(i) and proof, p.~4]{Bronder} uses this perturbation of \(W\) and its decomposition as a difference of conjugate cubes for a different price on placed tensors. We use that decomposition to attain a discriminant bound for prescribed lists. The determinant pencils are the binary cube construction of Bhargava \cite[\S2.1]{Bhargava}, up to sign conventions.

On a three-leg star with full leg ranks, absorb the integral leaf maps into the output matrices. This can only increase valuation prices by the ideal inequality, and identity leaves allow all such factorizations. Write a factorization as \(S=(A_1\otimes A_2\otimes A_3)S'\) with integral \(S'\). Put \(\mu(A)=\min v(A_{ab})\), also for vectors, \(d_i=v(\det A_i)\), \(\mu_i=\mu(A_i)\), \(g_i=d_i-2\mu_i\ge0\), and \(\Sigma=\sum_i d_i\). For lists of smaller masses \(s_i\in[0,1/2]\) the value of this frame is
\begin{equation}\label{eq:binary}
             \Sigma/2-\sum_i(1/2-s_i)g_i .
\end{equation}
For either \(S=L\) or \(W\), the zero slice on each leg is the unimodular matrix \(X\). Contracting \(S'\) on leg \(i\) by \(A_i^\tr e_0\) and taking determinants gives
\begin{equation}\label{eq:slice}
 d_j+d_k+2\mu_i\le d_j+d_k+2\mu(A_i^\tr e_0)\le0
       \qquad(\{i,j,k\}=\{1,2,3\}).
\end{equation}
Hence \(g_i\ge\max(0,\Sigma)\).

For \(L\), the determinant pencil \(pz_1^2-z_0^2\) becomes, for \(S'\), the pencil precomposed with \(A_i^{-\tr}\) and divided by \(\det A_j\det A_k\). Its discriminant has valuation \(2d-2\Sigma\), nonnegative by integrality, including at \(2\). Thus \(\Sigma\le d\). Equation~\eqref{eq:binary} is at most \(d(\sum_i s_i-1)_+\), by considering \(\Sigma\le0\) and \(\Sigma>0\) separately. Identity gives zero. With
\begin{equation}\label{eq:conjugate}
 B=\begin{pmatrix}1&1\\ w&-w\end{pmatrix},\qquad P=B/(2w),\qquad
 L=(B\otimes B\otimes P)(000-111),
\end{equation}
we have \(\Sigma=d\) and \(g_i=d\), giving \(d(\sum_i s_i-1)\). For \(W\) the standard support forces \(\sum_i s_i\le1\), since the three probabilities of a one sum to one and are each at least \(s_i\). For any such lists increase the \(s_i\) within their ranges until they sum to one. This only increases \eqref{eq:binary}, which at equality becomes
\[
 \sum_i(1/2-s_i)(d_j+d_k+2\mu_i)\le0.
\]
Identity attains zero. By Proposition~\ref{prop:support} these finite bounds prove feasibility as well. We have established the full triple prices
\begin{equation}\label{eq:triple}
 L:\ d(\textstyle\sum s_i-1)_+\quad\text{on the whole cube},\qquad
 W:\ 0\quad\text{on }\textstyle\sum s_i\le1 .
\end{equation}

\begin{example}[Two obstructions to naive minimization]\label{ex:wire}
For \(W\) with \(t_i=1\), \eqref{eq:triple} and strict entropy concavity give the unique optimizing lists \((m,m,m)\) and \(\exp L_p(W,t)=27/4\). At \(3\) a minimizing algebraic presentation would require a Gibbs ratio \(2\), whereas its log ratio belongs to \((\log3)\Q\). Thus a minimizing sequence really can be needed.

At \(2\) root the star at one of its leaves. The root is a two-by-two identity as a vector. The center map has columns \(X,00\) and its two child maps are identities. The exponentiated rooted cost is \(8\). A change on one outgoing wire to a leaf matrix \(g\) makes that leaf cost at least \(2|\det g|_2^{1/2}\) in multiplicative units. Restricting the other outgoing bit to zero in the center exposes a unit minor acted on by \(g^{-1}\), so its cost is at least \(2|\det g|_2^{-1/2}\). On the input wire alone the center changes to an isometric inclusion times \(g\), and the root pays \(\norm{g^{-1}}_{\max}\), giving product at least \(2\). Thus no single-wire change helps. Changing \emph{both} leaves to \(\diag(1,2)\) makes the center columns \(X/2,00\). The product is \(3(3/2)^2=27/4\).
\end{example}

\subsection{Joining the two triples}
Take
\begin{equation}\label{eq:T}
 T=X_{AB}X_{CD}+D_{AB}00_{CD},\qquad V=T\bo T^{\leftarrow},
\end{equation}
where the arrow interchanges \(AB\) and \(CD\). The middle cut is \(M=AB\mid CD\), and the order of cuts is \(A,B,C,D,M\). The two inner cores of \(T\) are \(L,W\) with the last indices paired. All five ranks are two, as the slices and the displayed middle factors are independent. Consider
\[
 x=(u,u,m,m,m),\qquad R_1=(b,b,h_0,h_0,h_0).
\]
In the standard \(W\) frame the three one-probabilities sum to one. Schur concavity and Jensen bound the sum of the three corresponding list entropies by \(3h_0\). The others sum to at most \(2b\).

We verify feasibility and the price of \(x\) simultaneously. After absorbing leaves as before, write the output matrices on \(L\) as \(A_1,A_2,P'\), and on \(W\) as \(C,F,Q\), with integral inner cores. The middle pairing is \(G=P'^\tr Q\). These choices include every end change by \eqref{eq:gauge}. Use \(d_A=v(\det A)\) for named matrices. The \(W\) pencil \(-z_0^2\) on leg \(Q\) gives
\[
                d_C+d_F\le 2\mu(Q^{-1}e_0)
\]
from the two square coefficients of the transformed integral pencil. Add this to the first two bounds \eqref{eq:slice} for \(W\) and divide by two. Since \(\mu(G)+\mu(Q^{-1}e_0)\le\mu(P'^\tr e_0)\), we get
\[
 d_C+d_F+d_Q+\mu(C)+\mu(F)+\mu(G)\le\mu(P'^\tr e_0).
\]
The value of a binary matrix at \(m\) is \((d_A+\mu(A))/3\). Consequently three times the tree value is at most
\[
 \tfrac32(d_1+d_2)+d_{P'}+\mu(P'^\tr e_0)
       \le d_1+d_2+d_{P'}\le d,
\]
using the stronger zero-slice bound in \eqref{eq:slice} and the discriminant on \(L\). Equality follows from \eqref{eq:conjugate} with \(W\) unchanged. Thus \(x\) is feasible and its price is \(d/3\). It attains the sum-entropy bound, so equal positive weights force this profile. The reversal has the analogous maximum at \(R_2=(h_0,h_0,b,b,h_0)\). By \eqref{eq:region} and Theorem~\ref{thm:A},
\begin{equation}\label{eq:full}
 R_*=R_1+R_2=(b+h_0,b+h_0,b+h_0,b+h_0,2h_0),
 \qquad \frac{C_p(V;R_*)}{\log p}=\frac{2d}{3}.
\end{equation}

\begin{figure}[b]
\centering
\includegraphics[width=.94\linewidth]{figures/reversal.pdf}
\caption{Each shaded pair in (a) is a single four-dimensional site of \(V\). The middle cut meets both pairings, with the roles of \(L,W\) reversed. In (b) the dashed segment ends at an upper bound for every grouping at its inherited targets. Dots mark the exact maximum for a single grouping with free targets and the exact five-cut value at \(R_*\).}
\label{fig:reversal}
\end{figure}

\paragraph{The field matters.}
If one restricts the one-copy optimization for \(T,x\) to ordinary \(\Q_p\) frames, its value is zero. Indeed let \((a,b')\) be either row of \(P'^{-1}\). By parity,
\(v(p(b')^2-a^2)=\min(1+2v(b'),2v(a))\).
Integrality of the corresponding square coefficient forces
\(v(a)\ge(d_1+d_2)/2\) and \(v(b')\ge(d_1+d_2-1)/2\).
Taking the determinant gives \(d_1+d_2+d_{P'}\le1/2\), hence at most zero since it is integral. Identity realizes zero. This differs from the operational value even though the substitutes are required to be integral.

\subsection{All single groupings}
There are \(15\) nonempty pendant subsets. With \(M\) oriented as \(CD\) one can also measure only \(A,B\), and with \(AB\) only \(C,D\). These give \(4+4-1=7\) further families. Repeating a complementary cut would give the larger of its two demands. Omitted legs may be assigned demand zero. Indeed the projection of the entropy region to the selected cuts is the region there, by \eqref{eq:domain} and the zero-weight convention in \eqref{eq:E}. A nonzero tensor has nonnegative entropies, so the same statement holds after relaxing all demands by a common gap. Equivalently one can merge the unused sites into a passive factor.

Without \(M\), the crossing \(AC\mid BD\) matrix of \(T\) is \(X\otimes X+D\otimes00\), reading the bit pairs as matrices. Factoring out the double flip leaves identity plus a square-zero correction because \((X\,00)^2=0\). The reversal and the product also have unit determinant. In the four-leg star factorization, taking this determinant bounds the sum of the normalized output determinant valuations by zero, since the remaining core is integral. Thus the uniform price is zero, attained at identity, and the uniform lists are feasible. Every lower demand therefore costs zero.

With \(CD\) measured, the two tensors on \(A,B,CD\) are the triples \(L,W\) embedded on their third legs by the respective column pairs \((X,00)\), \((X,D)\). Both have integral retraction reading \(01,00\). The grouped problem thus reduces to \(L\bo W\). Indeed these maps and their left inverses preserve congruences and cannot raise \(E^\theta\) by \cite[Theorem~6.8]{VZ}. Applying them to substitutes in both directions proves equality of thresholds. Measuring \(AB\) interchanges the factors. Proper subfamilies of these triples have zero price at all feasible targets. Contract an omitted leg by the zero-letter covector in each factor to obtain \(X\bo X\) on the remaining two. Its determinant is a unit. Any integral-core factorization on the measured legs leaves the contracted core integral and therefore has uniform price at most zero by this determinant. For a single measured leg one may first retain two. Identity gives the converse and feasibility.

For the full triple \eqref{eq:region} and \eqref{eq:triple} give exactly
\begin{equation}\label{eq:split}
 \min_{\substack{0\le s_i,t_i\le1/2,\ \sum_i t_i\le1\\
                 H_2(s_i)+H_2(t_i)\ge R_i,\ i=1,2,3}}
       d\left(\sum_i s_i-1\right)_+ .
\end{equation}
The cost never exceeds \(d/2\). The target \((b+h_0,b+h_0,b+h_0)\) attains it, since the two entropy sums are at most \(3b\) and \(3h_0\) with equality only at the uniform \(L\) and equal \(W\) lists. For the inherited target \((b+h_0,b+h_0,2h_0)\), choose
\[
 (s_1,s_2,s_3)=(5/12,5/12,5/12),\qquad (t_1,t_2,t_3)=(5/14,5/14,2/7).
\]
These give cost \(d/4\). To check the entropy constraints exactly, the exponentials of \(84\) times the respective slacks on the first and third legs are
\[
 \frac{2^{224}7^{35}}{3^{108}5^{65}}>1,\qquad
 \frac{2^{256}7^{35}}{3^{84}5^{95}}>1.
\]
These follow by inserting \(e^{84H_2(j/k)}=k^{84}/(j^{84j/k}(k-j)^{84(k-j)/k})\) and comparing integers. The first two legs agree. In fact the inherited triple cost is positive, since zero would force both entropy sums to be at most \(3h_0\), short of \(2b+4h_0\) in total.

Substitution of \(d=3/2\) at \(2\) and \(d=1/2\) otherwise proves the table of Theorem~\ref{thm:C}, illustrated in Figure~\ref{fig:reversal}. The restriction to intact sites is essential. Split the two tensor factors first, group \(CD\) in \(T\) and \(AB\) in the reversal, then pair corresponding remaining roles. This gives \(L\bo L\) up to split inclusions. At \(2(b,b,h_0)\) the cost is \(2d/3\), since the region of the square is twice the convex region of \(L\), and \eqref{eq:triple} gives \(d/3\) at \((b,b,h_0)\). The comparison only addresses one fixed grouping of the four original sites.

\section{A common-profile inequality across places}\label{sec:height}
For singleton legs Yan and Gan \cite[Theorem~5.1]{Slice} compare heights using distinct test alphabets. The descendant spaces here can overlap. Instead we put global filtrations on the individual \emph{ends} of the edges and compare their relative positions. We use the tensor product theorem of Chen and Yuan \cite[Theorem~1.2 and Corollary~7.3]{CY}.

\begin{proposition}\label{prop:height}
For \(T\) integral, every \(x\in\D(T)\) and every center \(f\),
\[
                      \sum_p\price_p(T,x)\le U_\infty^f(T,x).
\]
Here the finite prices allow algebraic frames and include the factors \(\log p\).
\end{proposition}

\subsection{Filtrations and a comparison lemma}
Let \(K\) be a number field with its usual proper adelic curve, absolute values extending the ordinary ones on \(\Q\), and weights
\(\nu_w=[K_w:\Q_v]/[K:\Q]\) at \(w\mid v\). Use Hermitian norms at infinity and split ultrametric norms at the finite places, standard in a fixed basis away from finitely many places. A split norm on a basis \(b_i\) has the form \(\max_i |c_i|_w e^{a_i}\) on \(\sum_i c_i b_i\), with real \(a_i\). These norm families and their duals are measurable and dominated. Tensor norms are Hilbert at infinity and the injective ultrametric tensor norm elsewhere, which is the weighted maximum in product splitting bases. These are precisely the hypotheses of \cite[\S\S2.1--2.5]{CY} over this countable field of characteristic zero.

Use increasing filtrations with weights equal to the \emph{negatives} of the slopes of the semistable grades of the Harder--Narasimhan filtration. Thus the total weight is the negative Arakelov degree, the sum of local log determinant norms of a fixed determinant vector with weights \(\nu_w\). Duality negates weights and takes the annihilator flag. An everywhere contractive map preserves filtration levels. In fact the quotient by the kernel of a nonzero map between semistable bundles has slope at least the source slope, and its image has slope at most the target slope. Contractivity makes the former no larger than the latter by the degree comparison in \cite[(2.7)]{CY}. Applying this successively to the grades shows that the map from a source step to the quotient by the corresponding target step vanishes. Chen and Yuan's Corollary~7.3 gives the sum filtration on tensor products. Standard physical spaces have weight zero, as a sum of standard lines of slope zero.

For two increasing filtrations \(\mathcal F,\mathcal G\) on one vector space split them in a common adapted basis. Write \(\Delta(\mathcal F,\mathcal G)\) for the decreasing rearrangement of the differences of weights, second minus first. This list is independent of the basis by the dimensions of the intersection quotients. For a \(k\)-space \(U\) let \(d_{\mathcal F}(U)\) be the sum of its induced filtration weights. Then
\begin{equation}\label{eq:flagtri}
 \sum_{i=1}^k\Delta_i(\mathcal F,\mathcal G)
       =\max_{\dim U=k}\{d_{\mathcal G}(U)-d_{\mathcal F}(U)\}.
\end{equation}
Indeed each total is the largest weight of a nonzero Pl\"ucker coordinate, by wedging a filtration-adapted basis of \(U\) extended to the ambient space. On the common nonzero coordinates, \(\max_I b_I-\max_I a_I\le\max_I(b_I-a_I)\) by taking an index maximizing \(b_I\), and a coordinate space attains it. Inserting an intermediate filtration proves a triangle inequality in majorization order, with total weights telescoping.

\begin{lemma}\label{lem:adelic}
For two such norm families on the same space, let \(z_w\) be the decreasing list of local log length changes in a common orthogonal or splitting basis. For their negative-slope filtrations,
\[
                \Delta(\mathcal F,\mathcal G)\preceq\sum_w \nu_w z_w .
\]
The same holds along an isomorphism by pulling back the target norms.
\end{lemma}
\begin{proof}
First stretch \(k\) basis directions by \(e^c\), \(c\ge0\), at a single place \(w\). The identity from the new space to the old is contractive, so every paired weight difference is nonnegative. Scaling the whole new norm there by \(e^{-c}\) makes the other identity contractive. Such a scalar shift leaves the flag fixed and adds \(-\nu_wc\) to every negative slope, by the degree formula for each subquotient. Thus every difference is at most \(\nu_wc\). The determinant gives total \(k\nu_wc\), proving majorization by \(k\) copies of \(\nu_wc\) followed by zeros. Now split each local change into a scalar and nested positive stretches using successive differences in \(z_w\). A common splitting basis at a finite place exists by \cite[Proposition~1.14]{BE}. Apply \eqref{eq:flagtri} over all steps and places. The ordered stretch lists add to the stated right side.
\end{proof}

\subsection{Applying the comparison to the pairings}
\begin{proof}[Proof of Proposition~\ref{prop:height}]
Fix a rational reference presentation. Choose a finite set of primes containing those where a core is nonintegral or a pairing is nonunimodular. At each selected \(p\) choose an arbitrary admissible presentation over a finite \(F_p/\Q_p\), and independently choose one admissible real presentation. Transport their coordinate norms back to the reference end spaces by \eqref{eq:gauge}.

There is a Galois number field \(K\) with embeddings \(F_p\hookrightarrow K_w\) at every \(w\mid p\) for the chosen primes. Indeed approximate a defining separable polynomial of each \(F_p\) by a polynomial over \(\Q\) of the same degree. By Krasner's lemma a sufficiently close one generates the same local extension \cite[Lemma~5.4.1 and following paragraph]{Paulin}. Take the compositum of normal closures and use conjugacy of the places above \(p\). We need embeddings of valued fields, without any requirement that the individual local frame entries be global.

Extend the reference spaces to \(K\). Install the chosen norms at every place above each selected prime, the real metrics with their complexifications at infinity, and the reference norms elsewhere. Every core, viewed as a map from the dual of the input end fixed by \(f\), is contractive everywhere. This follows at finite places from integrality of its coefficients in the designated bases. All spaces satisfy the preceding adelic hypotheses.

For each edge \(e=ij\) identify \(V_i\) with \(V_j^\vee\) by \(D_e\). Choose paired bases adapted to the two negative-slope flags, and let \(a_i,a_j\) be their primal weights in paired order. The local change lists for this isomorphism are \(s(D_{e,\infty})\) and \(-b_p(D_{e,p})\), since in the chosen local coordinates the map is the corresponding pairing, up to transpose. The weights of places over each \(v\) sum to one. Lemma~\ref{lem:adelic} gives
\begin{equation}\label{eq:edgeheight}
 -(a_i+a_j)\preceq
            s(D_{e,\infty})-\sum_{p\text{ selected}} b_p(D_{e,p}).
\end{equation}
The omitted primes have zero change list.

The sum of the primal weights in any supported core tuple is at most zero. Indeed its output weight is at most the negative of the input weight by contractivity and the tensor filtration theorem. View the paired global bases in \(\C\) by an embedding. The matched laws for \(x\in\D(T)\) give marginals \(m_e\preceq x_e\). Average the supported inequalities, then use rearrangement and \eqref{eq:edgeheight} to obtain
\[
 0\le\sum_{e=ij}m_e\cdot[-(a_i+a_j)]
 \le\sum_e x_e\cdot\left(s(D_{e,\infty})-\sum_{p\text{ selected}} b_p(D_{e,p})\right).
\]
In the second step one first pairs decreasing rearrangements, then enlarges each list in majorization order against a decreasing list. Take the independent suprema at the finite places and the infimum at infinity. Since all finite prices are nonnegative, the supremum over finite sets proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Choose \(x\in\D(T)\) with \(\HH(x)\ge R^*\) by \eqref{eq:domain}, and choose \(f\) with \(R^*_f=\max_e R_e^*\). The same \(x\) meets the original demand in either problem. Theorem~\ref{thm:A} and Proposition~\ref{prop:height} imply
\[
 \sum_p C_p+\tfrac12 R^*_f
 \le\sum_p\price_p(T,x)+\tfrac12 H(x_f)
 \le h_\infty^f(T,x)\le C_\infty .
\]
The zero substitute gives the remaining inequality.
\end{proof}

\appendix
\section{Field of definition and finite-power errors}\label{sec:field}
The distinction between algebraic and ordinary frames in Section~\ref{sec:example} is a one-copy effect for the optimized rates. We give a bound independent of the power for the entropy-regularized problem, and contrast it with a single Schur component. In this appendix \(p,T\) are fixed. Write \(L_p^0\) and \(\price_p^0\) for the presentation infimum in \eqref{eq:L} and supremum in \eqref{eq:finite} over \(\Q_p\). No minimax identity over the discrete value group is assumed.

\begin{lemma}\label{lem:poly}
The attainable sorted valuation arrays \((b_p(D_e)/\log p)_e\) over \(\pbar\) are exactly the rational points of a finite union of closed rational polyhedra. One finite extension suffices to attain every bounded-above linear objective on these arrays.
\end{lemma}
\begin{proof}
Absorb Smith units into the cores and take nonzero diagonal pairings. Stratify by the zero entries of the cores, setting those entries to zero. The remaining core entries and diagonal factors are torus coordinates, and contraction to \(T\) imposes polynomial equations there. There is no further open condition on the cores, since the prescribed cut ranks force injectivity of the half maps. For each irreducible component of the reduced locus over \(\pbar\), the tropicalization is a finite union of rational polyhedra and every point in the value group lifts \cite[Definition~2.1.3, \S2.2 (1),(3), Remark~4.2.6]{OP}. The value group in valuation units is \(\Q\). Intersect with nonnegative core valuations and the ordering inequalities on the diagonal valuations, then project. Rational points of the projected polyhedra have rational points in their fibers by rational linear feasibility, hence lift to actual presentations. Each nonempty polyhedron is the convex hull of finitely many rational points plus a finitely generated recession cone, allowing lineality. A bounded-above objective attains its maximum at one of these generating points. Lift all the finitely many points and take a compositum.
\end{proof}

\begin{proposition}\label{prop:bounded}
For \(t>0\) there is a finite extension degree \(d\) depending on \(T,p,t\) such that for every \(N\),
\begin{equation}\label{eq:bounded}
 0\le L_p^0(T_N,t)-NL_p(T,t)
 \le (2|\ee|+|\mathcal V|)\log p+\sum_e t_e\log d ,
\end{equation}
where \(\mathcal V\) is the vertex set.
\end{proposition}
\begin{proof}
Normalize a minimizing sequence as in the proof of Proposition~\ref{prop:product}. The determinant bounds there bound all Smith logs, so a subsequence of the valuation arrays converges. The limit lies in a closed polyhedron of Lemma~\ref{lem:poly}. Cut it by a bounded rational box containing the limit, express the limit as a convex combination of rational vertices, and lift these vertices over one finite extension \(F\) of degree \(d\).

Regard the lifted presentations as choices of split norms on the end spaces of a fixed reference presentation over \(F\). Allow arbitrary real log lengths in splitting bases. The core tensor norms must be at most one. At each end two such norms have a common splitting basis \cite[Proposition~1.14]{BE}. Interpolating their log lengths preserves all core inequalities. Pairing prefixes are log exterior norms, maxima of affine functions of the lengths, by the weighted minor formula. Explicitly for basis lengths \(e^{a_i},e^{b_j}\) at the two ends the \(k\)-prefix is the maximum of
\(\log|\det D_{I,J}|_p-\sum_{i\in I}a_i-\sum_{j\in J}b_j\).
This follows by evaluating the exterior pairing in the chosen bases and in paired bases splitting the norms. Iterate two-point interpolation with the convex coefficients. The resulting prefixes are at most those of the limiting list. Thus the cost is at most \(L_p(T,t)\). It cannot be smaller, since in fixed splitting bases the core inequalities on log lengths in units of \(\log p\) are rational linear inequalities. Approximation within them by rational points is realizable by genuine frames over finite extensions, and the cost is continuous.

On each edge choose paired bases splitting the two norms, by simultaneous splitting of one norm and the transported dual of the other. Tensor the bases and norms \(N\) times. The core bounds persist, the pairing log lists consist of word sums and the cost is \(NL_p(T,t)\). Round each word's log length down to a multiple of \(\log p\). Core norms can only decrease. A pairing log subtracts the two end lengths, so each increases by less than \(2\log p\). The rounded norms come from bases over \(F\) by powers of \(p\). This costs at most \(2|\ee|\log p\) by monotonicity and translation of \(\ell_t\).

Absorb the pairings into a rooted presentation. To descend it, use the coordinate construction of Section~\ref{sec:witness}. We give the cost check since its dimension dependence matters. Transpose each nonroot map to compute toward the parent. First multiply the field indices of the children by the integral multiplication table, inserting the coordinates of \(1\) at a leaf. Then apply the matrix obtained by restriction of scalars of the transposed map. The first operation is integral. Smith units become unimodular over \(\Q_p\). Multiplication by a scalar of valuation \(a\) has all \(d\) base valuations in \([\lfloor a\rfloor,\lceil a\rceil]\), by inclusions of fractional ideals. Consequently the cost per nonroot map increases by at most \(\log p+t_e\log d\). The root remains integral, so its first coordinate has norm at most one. Relative to the original root norm the log cost increases by at most \(\log p\), by rounding the minimum valuation down as in Section~\ref{sec:witness}. Transposition preserves factors, and Lemma~\ref{lem:compression} compresses the enlarged wires over \(\Q_p\). This proves the upper bound. The lower bound follows from \eqref{eq:product} and inclusion of the fields.
\end{proof}

\begin{corollary}\label{cor:maximal}
For a coordinatewise maximal \(R\in\K(T)\) there is a unique \(x\in\D(T)\) realizing \(R\), and
\[
 \lim_{N\to\infty}\frac{\price_p^0(T_N,x^{[N]})}{N}
 =\sup_{N\ge1}\frac{\price_p^0(T_N,x^{[N]})}{N}
 =\price_p(T,x)=C_p(R).
\]
\end{corollary}
\begin{proof}
Every realizing tuple has entropy vector exactly \(R\). Two different tuples would improve at least one coordinate on averaging by strict concavity. Let \(\delta\downarrow0\) in \eqref{eq:near}. Compactness forces the tuples to converge to \(x\), and at every fixed \(N\) their sorted powers lie in the closed \(\D(T_N)\). Thus \(x^{[N]}\) is the unique realization of \(NR\). The powered dual \eqref{eq:dual} gives \(\price_p(T_N,x^{[N]})=N\price_p(T,x)\), an upper bound for the ordinary price. Conversely Gibbs evaluation gives
\[
 -\price_p^0(T_N,x^{[N]})\le L_p^0(T_N,t)-Nt\cdot R .
\]
Divide by \(N\), apply \eqref{eq:bounded} for fixed \(t\), and then take the infimum over \(t\) in \eqref{eq:dual}.
\end{proof}

The same comparison works for any feasible joint or weighted demand if one minimizes \(\price_p^0(T_N,y)\) over \emph{all} lists meeting the powered demand. Indeed the algebraic powered minimum is \(NC_p\), an upper bound for this ordinary minimum. Gibbs evaluation bounds the negative of the latter above by \(L_p^0(T_N,t)-Nt\cdot R\), or by \(L_p^0(T_N,\tau\theta)-N\tau a\). The same limits give convergence after division by \(N\). Example~\ref{ex:sorting} explains why one should not substitute an arbitrary fixed product list.

\subsection{A logarithmic discrepancy for individual components}
For any fixed alphabet dimension \(D\) the entries of \(P_\lambda\) have valuations at least \(-O_{p,D}(\log(N+1))\). Indeed in the generic \(D\times D\) matrix \(X\), Schur--Weyl duality gives
\[
 \operatorname{Tr}(P_\lambda X^{\otimes N})=\dim[\lambda]\,s_\lambda(X)
\]
with \(s_\lambda\) the Schur character, integral in the entries by the integral symmetric polynomial theorem applied to the eigenvalues. On the left the monomial determines a contingency table of two words. Simultaneous permutation invariance makes its coefficient a single projector entry times the orbit multinomial. By the digit formula for valuations of factorials the latter has valuation \(O_{p,D}(\log(N+1))\).

Insert the projections on the wires as in Proposition~\ref{prop:support}, now with Smith-diagonal pairings. On each projected word the type is majorized by the normalized shape. Its pairing log size is therefore at most \(N(\lambda_e/N)\cdot z(D_e)\). Integral cores, the projector bound and the ultrametric inequality give, on taking the infimum,
\begin{equation}\label{eq:component}
 w(Z_{\boldsymbol\lambda}(T))\le Nh(T,\boldsymbol\lambda/N)+O_{p,T}(\log(N+1))
\end{equation}
for nonzero terms. The constant is uniform in the extension defining the presentation.

Take the bipartite identity \(I_2\) and \(N=2m\). The optimal ordinary cost is exactly \(Nt\log2\) and \(h=0\) by the ideal inequality. Vectorizing the identity identifies \(Z_{(m,m)}\) with the projector itself. It is supported on words of weight \(m\) and has rank \(\binom{2m}{m}-\binom{2m}{m-1}\). Indeed the \(\GL_2\)-modules are \(\det^j\otimes\operatorname{Sym}^{2m-2j}\), and all except \(j=m\) contribute once to both adjacent weights per Specht copy \cite[Theorem~5.5]{VZ}. By permutation invariance the central diagonal entries are all equal, hence are \(1/(m+1)\) by the trace. At \(m=p^k-1\) this gives \(w(Z_{(m,m)})\ge\log(m+1)\). The logarithmic remainder in \eqref{eq:component} is therefore necessary even when the error in \eqref{eq:bounded} vanishes.

\section*{Contributions}
Mark Gladden directed the research and takes responsibility for the manuscript. AI tools contributed to the mathematical derivations, criticism of the arguments, literature review, computations and preparation of the text and figures. The results are justified by written proofs.

\small
\setlength{\bibsep}{5pt}
\raggedright
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}

%% file: joint.tex
\section{One substitute at several places}\label{sec:joint}

Fix a finite set \(S\) of places. Require a single rational \(Y_j\) at each
length in \eqref{eq:loss}, integral at every selected prime. Test the
\emph{same difference} \(T_{N_j}-Y_j\) everywhere. Use precision
\(l_{p,j}\log p/N_j\) for congruence modulo \(p^{l_{p,j}}\) in
\(\Z_p\), and at infinity use
\[
               -N_j^{-1}\log\norm{T_{N_j}-Y_j}_F .
\]
Thus we reverse the sign of the error exponent in \eqref{eq:thresholds}.
Let \(\mathcal A_S\) consist of finite vectors \(c\), with \(c_p\ge0\)
at primes, that are lower bounds on \emph{all the liminfs} for some
such sequence. The gap is fixed along the sequence. It may shrink
when taking the closure \(\overline{\mathcal A_S}\).

Scalar approximation at several places has precedents in the Chinese
remainder argument of Eto \cite[Lemma~6.3]{EtoCRT} for a fixed
subadditive exponential functional and in the choice of scalars in
\cite[Lemma~2.12]{OAIAdelic}. For simultaneous congruences and Frobenius
error on weighted diagonal labels with a common network, see
\cite[Theorem~5]{Layered} and Huang \cite[Theorem~8.5]{Huang}.
Here the constraint on a joint demand is that the same weights on the
cuts must witness loss for all places.

\subsection{The common weights}

Write \(\Delta\) for the whole probability simplex on \(\ee\).
Fix any center \(f\) for the real price. On \(\D(T)\) put
\[
 F_p(x)=\price_p(T,x),\qquad F_\infty(x)=-h_\infty^f(T,x),\qquad
 b_v(\omega,t)=
 \min_{\substack{x\in\D(T)\\ \omega\cdot\HH(x)\ge t}}F_v(x)
 \quad (0\le t\le E^\omega(T)).
\]
The functions \(F_v\) are convex and lower semicontinuous. The minima
exist by Proposition~\ref{prop:support}. By Theorem~\ref{thm:A} at
\(R=0\), where only zero loses, their unconstrained values are
\[
 b_p^0=-\log\norm T_{\max,p},\qquad
 b_\infty^0=-\log\norm T_F,\qquad b_v^0=b_v(\omega,0).
\]
Here \(\norm T_{\max,p}=\max_i|T_i|_p\). Define the box
\[
 \mathcal B_S(\omega,t)=
 \{c\in\R^S:c_v\le b_v(\omega,t)\ (v\in S),\
                 c_p\ge0\ \text{at primes}\}.
\]

\begin{main}[Common approximation]\label{thm:joint}
For every \(\omega\in\Delta\), including boundary weights, and
\(0\le a\le E^\omega(T)\), the scalar and joint regions satisfy
\begin{align}
 \mathcal A_S(\omega,a)&=
 \begin{cases}
    \mathcal B_S(\omega,0),&a=0,\\
    \displaystyle\bigcup_{0\le t<a}\mathcal B_S(\omega,t),&a>0,
 \end{cases}
 \qquad
 \mathcal A_S(R)=
       \bigcup_{\omega\in\Delta}\mathcal A_S(\omega,\omega\cdot R),
 \label{eq:joint-raw}\\
 \overline{\mathcal A_S(\omega,a)}&=\mathcal B_S(\omega,a),
 \qquad
 \overline{\mathcal A_S(R)}=
 \overline{\bigcup_{\omega\in\Delta}\mathcal B_S(\omega,\omega\cdot R)} .
 \label{eq:joint-closed}
\end{align}
Both statements hold with substitutes at every sufficiently large length
\(N\), with a common denominator per length and each numerator bounded
in absolute value, like the denominator, by \(\exp(O(N))\). For finite
places alone the substitutes can be integral. With infinity included
the denominator can be a power of any one fixed prime outside \(S\).
\end{main}

\begin{proof}
\emph{Necessity.}
If \(a=0\) only zero loses, and zero realizes the baseline box.
Otherwise, given a scalar loss gap \(\gamma\), take
\(\max(0,a-\gamma)<t<a\). For every \(x\in\D(T)\) with
\(\omega\cdot\HH(x)\ge t\), the sequence loses the feasible joint
demand \(\HH(x)\) with any gap in \((0,t-a+\gamma)\).
At a single prime the converse of Theorem~\ref{thm:A} applies unchanged.
Indeed the reduced common denominator is prime to \(p\), so for this
local bound we can multiply by a nonzero multiple of that denominator
congruent to one modulo \(p^{l_{p,j}}\). Scaling preserves \eqref{eq:E}.
Thus each precision limsup is at most the local optimum at \(\HH(x)\),
which is at most \(F_v(x)\), also at infinity with the indicated sign.
Minimizing gives the scalar necessity without requiring positive weights.

For joint loss choose a witnessing \(\omega_j\in\Delta\) at each length
by \eqref{eq:E}, arbitrary on zero terms. Pass to one subsequence on which
\(\omega_j\to\omega\). For nonzero \(Y_j\),
\[
 \frac{|E^{\omega_j}(Y_j)-E^\omega(Y_j)|}{N_j}
 \le \max_{e}\log d_e\,\norm{\omega_j-\omega}_1 ,
\]
where \(d_e\) is the one-copy dimension of side \(S_e\). Indeed on any
further power the partition on this cut has at most \(d_e^{N_j}\)
rows. Since \(\omega_j\cdot R\to\omega\cdot R\), the subsequence
eventually loses the scalar level \(\omega\cdot R\) with gap
\(\gamma/2\). Every liminf lower bound survives. Conversely scalar
loss at that level implies joint loss with any smaller gap.

\emph{One truncation.}
For \(0<t<a\) form the rational tensor
\[
 Y'_N=\sum_{\omega\cdot\HH(\boldsymbol\lambda/N)<t}
                          Z_{\boldsymbol\lambda}(T).
\]
As in Section~\ref{sec:witness}, the polynomial number of terms,
the isotypic rank bounds and \eqref{eq:spectral} give
\(E^\omega(Y'_N)\le Nt+O(\log(N+1))\).
At every prime the omitted terms satisfy the component estimate
\eqref{eq:component} proved in the appendix. Their profiles are in
\(\D(T)\) whenever nonzero, so the ultrametric inequality gives
\begin{equation}\label{eq:joint-prime}
 \log\norm{T_N-Y'_N}_{\max,p}
           \le -Nb_p(\omega,t)+O_{p,T}(\log(N+1)).
\end{equation}
For infinity take \(\tau,\eta>0\). Orthogonality and
\eqref{eq:moment} give
\[
 \limsup_{N\to\infty} N^{-1}\log\norm{T_N-Y'_N}_F
 \le L_\infty(T,\tau\omega+\eta\one)-\tau t .
\]
By \eqref{eq:gibbs}, adding \(\eta\one\) to the coefficients in the
maximum costs at most \(\eta\sum_e\log r_e\). Let \(\eta\downarrow0\),
then take the infimum over \(\tau>0\). The scalar separation argument
of \eqref{eq:dual} applied to \(\omega\cdot\HH\) gives the bound
\(-b_\infty(\omega,t)\). The tensor \(Y'_N\) is independent of both
parameters.

\emph{Denominators and integrality.}
Let \(D_N\) be the least positive common denominator of \(Y'_N\).
In the projector calculation preceding \eqref{eq:component} on an
alphabet of size \(d\), each entry has denominator dividing an orbit
multinomial \(N!/\prod_{a,b=1}^d n_{ab}!\). At each \(p^j\le N\)
the floor difference in Legendre's formula is at most \(d^2\).
Thus \(D_N\) divides
\(\operatorname{lcm}(1,\ldots,N)^{\sum_e d_e^2}\), since products
add denominator exponents and sums take at most the maximum.
Chebyshev's estimate gives \(\log D_N=O(N)\). By orthogonality,
\(\norm{Y'_N}_F\le\norm T_F^N\), so the integral tensor
\(A_N=D_NY'_N\) already has entries of size \(\exp(O(N))\).

For each selected prime with \(b_p=b_p(\omega,t)>0\), take
\[
 l_p=\left\lfloor
 \frac{Nb_p-K_p\log(N+1)}{\log p}\right\rfloor
\]
for a sufficiently large constant \(K_p\) and all large \(N\).
By \eqref{eq:joint-prime}, \(Y'_N\equiv T_N\bmod p^{l_p}\)
there, so \(p\nmid D_N\). At \(b_p=0\) take \(l_p=0\).
Put \(M=\prod_{p\in S,\ p<\infty}p^{l_p}\). Then
\(\gcd(D_N,M)=1\) and \(\log M=O(N)\). With only finite places choose
\(1\le z\le M\) such that \(D_Nz\equiv1\bmod M\) and use \(zA_N\).

If infinity is included, fix a prime \(r\notin S\) and take \(Q\)
the least power of \(r\) at least \(D_N M e^{CN}\), where
\(C>\max(0,\log\norm T_F+b_\infty(\omega,t))\). Choose \(z\in\Z\)
in the residue class \(D_Nz\equiv Q\bmod M\) with
\(|D_Nz-Q|\le D_NM\), by rounding in that class. Use \(zA_N/Q\).
The multiplier \(D_Nz/Q\) on \(Y'_N\) is nonzero, preserves the
positive congruences and differs from one by at most \(e^{-CN}\)
at infinity. The added Frobenius error is at most
\(e^{-CN}\norm T_F^N\). All selected primes have integrality, even
when \(l_p=0\), and \(Q,|z|\) are \(\exp(O(N))\).
Both constructions preserve the scalar gap \((a-t)/2\) for large
\(N\). For \(t=0\) simply take zero. This proves \eqref{eq:joint-raw}.

\emph{Closure.}
As \(t\uparrow a\), \(b_v(\omega,t)\uparrow b_v(\omega,a)\) by
compactness, continuity of entropy and lower semicontinuity of \(F_v\).
A single \(t\) works to any given tolerance for the finitely many
places, keeping zero prime rates at zero. This gives the scalar closure.
Taking the closure of the union in \eqref{eq:joint-raw} now proves
\eqref{eq:joint-closed}.
\end{proof}

The integrality correction can be necessary. For \(T=\diag(1,3)\)
take \(t=H_2(1/4)\), \(N=8n+2\), \(k=2n+1\). On words of weight
\(k\) the matrix \(T_N\) is \(3^k I\). The cutoff keeps the shapes
\((N-j,j)\) with \(j<k\). The corresponding sum of projectors on
this weight space has trace \(\binom N{k-1}\), since each such
Specht module occurs once there and these are exactly the summands on
weight \(k-1\) by two-letter Schur--Weyl duality. Its diagonal is
constant by permutation invariance. Thus the diagonal of \(Y'_N\)
there is \(3^k\binom N{k-1}/\binom Nk=3^k(2n+1)/(6n+2)\), which
fails integrality at \(2\).

\subsection{Obstructions from at most as many places as cuts}

For a fixed scalar demand the precise difference between the two
regions is simple. In the closed box replace each bound strictly above
\(b_v^0\) by a strict inequality, leaving all baseline bounds closed.
This gives \(\mathcal A_S(\omega,a)\). Indeed for \(0\le\alpha<1\)
mix a minimizing profile at \(a\) with an unconstrained minimizer.
Concavity of entropy and convexity of \(F_v\) give
\[
 b_v(\omega,\alpha a)\le
       \alpha b_v(\omega,a)+(1-\alpha)b_v^0 .
\]
Now use \eqref{eq:joint-raw} and left continuity. In
Example~\ref{ex:diag}, \(u_R\log p\) for \(R>0\) belongs to the
closure but no one sequence with a fixed gap attains it.

For a joint demand write \(m=|\ee|\). With \(c\) fixed define
\[
 U_v=\{\HH(x):x\in\D(T),\ F_v(x)<c_v\},\qquad
 P=\operatorname{conv}\bigcup_{v\in S}U_v,\qquad
 O=R+[0,\infty)^m .
\]
The convex hull of the empty set is empty.

\begin{proposition}[Mixtures of entropy vectors]\label{prop:obstruction}
One has
\[
 c\in\mathcal A_S(R)\ \Longleftrightarrow\ \overline P\cap O=\varnothing,
 \qquad
 c\in\overline{\mathcal A_S(R)}\ \Longleftrightarrow\ P\cap O=\varnothing .
\]
Equivalently, failure in the closed region is witnessed by a convex
combination of at most \(m\) profiles' entropy vectors dominating \(R\),
each profile satisfying \(F_v(x)<c_v\) at its own distinct place.
For failure before closure use \(F_v(x)\le c_v\) at places with
\(c_v>b_v^0\) only. In either problem a request is feasible if and
only if every restriction to at most \(m\) places is feasible.
\end{proposition}

\begin{proof}
If \(P\) is empty the baseline box suffices. Otherwise the baseline
fails, and \eqref{eq:joint-raw} gives for every attainable request a
weight \(\omega\) and \(t<\omega\cdot R\) with
\(\omega\cdot u<t\) on each \(U_v\). Thus
\(\omega\cdot u\le t\) on \(\overline P\).
Conversely the closed hull is compact by boundedness of entropy.
If disjoint from \(O\), it can be strictly separated from \(O\),
with the larger values on \(O\). The normal is nonnegative since
\(O\) is unbounded in every positive coordinate direction.
Normalize it to \(\omega\in\Delta\) and take \(t\) strictly between
its supremum on \(\overline P\) and \(\omega\cdot R\). Then \(t>0\)
and \(b_v(\omega,t)\ge c_v\) everywhere. This proves the first test.

A point of \(P\cap O\) uses finitely many strict inequalities, so the
same mixture excludes a neighborhood of \(c\) by the first test.
If \(P\cap O=\varnothing\), lower all requests by \(\epsilon>0\),
flooring the prime requests at zero. The closures of the new sets
\(U_v\) lie in the old ones by compactness and lower semicontinuity
(a zero prime request gives the empty set). Their union is compact
since \(S\) is finite, so its convex hull is compact and contained
in \(P\). The relaxed requests therefore pass the first test.
Let \(\epsilon\downarrow0\).

For \(c_v>b_v^0\), \(\overline{U_v}\) is exactly the entropy image
of \(F_v\le c_v\). One inclusion follows by compactness and the other
by mixing with a minimizer at \(b_v^0\). Otherwise \(U_v\) is empty.
Thus \(\overline P\) is the convex hull of the union of these compact
images. For either intersection, start with a finite mixture witnessing
it and restrict to the polytope spanned by the vectors used. If this
polytope has dimension \(m\), move the point in direction \(\one\)
as far as possible in it, still inside \(O\). The endpoint lies in
a proper face. In either case Carath\'eodory's theorem in dimension at
most \(m-1\) gives at most \(m\) vectors. Combine repeated places by
averaging their profiles with the conditional weights. Convexity
preserves the required cost condition and concavity only raises the
averaged entropy coordinates. This proves both certificates and the
restriction assertion.
\end{proof}

\subsection{Sharpness by diagonal minors}

\begin{proposition}\label{prop:sharp}
For distinct primes \(p_1,\ldots,p_m\) take the tensor product of
\(\diag(1,p_i)\) on disjoint pairs of sites, testing the first site of
each pair. Put \(S=\{p_1,\ldots,p_m\}\), \(L=\log2\),
\(R=s\one\) with \(0<s<L\), and \(\delta=L-s\). With
\(t_i=c_{p_i}/\log p_i\), the closed region is exactly
\begin{equation}\label{eq:tradeoff}
 0\le t_i\le H_2^{-1}(s)\quad(1\le i\le m),\qquad
 \sum_{i:\,t_i>0}\frac{\delta}{L-H_2(t_i)}\le1 ,
\end{equation}
where the inverse takes values in \([0,1/2]\). Before closure the
sum must be strictly less than one. The place bound in
Proposition~\ref{prop:obstruction} is sharp for both regions.
\end{proposition}

\begin{proof}
Group the untested sites as a passive root. The full entropy corner
is feasible, since invertible maps on the root give identity pairs,
whose uniform rectangular shapes occur simultaneously on even powers.
We give a direct proof of the tradeoff. Use the diagonal minor test
of \cite[p.~1]{Slice}, also used for multiple prime congruences in
\cite[proof of Theorem~5]{Layered}.

At length \(N\) the matrix against the root is diagonal with entries
\(\prod_i p_i^{|u_i|}\) for binary words \(u_i\) of length \(N\).
For a positive request \(t_i\), fix \(0<x_i<\min(t_i,1/2)\).
Eventually \(l_{p_i}>Nx_i\). Keep rows with \(|u_i|\le Nx_i\)
and all other words unrestricted, and the matching columns.
Dividing each such row of the substitute by its target diagonal
entry gives the identity modulo \(p_i\) on this square block.
Hence the original block is invertible over \(\Q\). After restriction,
a map on the root alone gives identity pairs of dimensions
\(d_i'=\sum_{j\le Nx_i}\binom Nj\) and \(2^N\) on every other
tested site. These maps intertwine the tested projectors on all
further powers. Taking uniform rectangular shapes on a common
multiple of the dimensions gives, for every \(\omega\in\Delta\),
\[
 \frac{E^\omega(Y)}{N}\ \ge\
 L-\omega_i\bigl(L-N^{-1}\log d_i'\bigr),\qquad
 N^{-1}\log d_i'=H_2(x_i)+o(1)
\]
by the binomial estimate.

For a gap \(\gamma>0\) a single witnessing weight at each length must
give \(E^\omega(Y)/N<s-\gamma\). For the positive requests the preceding
bounds hold simultaneously. Pass to a convergent subsequence of these
weights and then let each \(x_i\uparrow\min(t_i,1/2)\). The limit obeys
\[
 \omega_i\bigl(L-H_2(\min(t_i,1/2))\bigr)\ge\delta+\gamma .
\]
Thus each positive \(t_i<1/2\), and summing the resulting lower
bounds on the weights gives the strict version of \eqref{eq:tradeoff}.
Zero requests contribute no condition. In a limit of requests retain
just the indices positive in the limit to obtain the weak inequalities.

Conversely, under the strict sum condition choose weights satisfying
\(\omega_i(L-H_2(t_i))>\delta\) for all positive requests. Keep the
diagonal entries where \(|u_i|<\lfloor Nt_i\rfloor\) for at least
one such \(i\), and set all other entries to zero. The omitted entries
have all prescribed divisibilities. Split the retained entries by the
first qualifying index. The part assigned to \(i\) has rank at most
\(\exp(NH_2(t_i)+o(N))\) at \(i\) and at most \(2^N\) on the other
tested legs. By \eqref{eq:spectral} the sum has a fixed loss gap
for large \(N\). With no positive requests take zero. Decrease all
positive requests slightly to recover equality by closure.

For \(m\ge2\) take \(t_i=1/4\) and
\(\delta=(L-H_2(1/4))/(m-1/2)\). Each summand is \(1/(m-1/2)\).
Any \(m-1\) requests therefore fit with a fixed gap, while all \(m\)
fail even in closure. For \(m=1\) take a request above the single
optimum.
\end{proof}

For two primes the individually optimal rates cannot coexist, since
each alone uses the whole weight. If \(s\le L/2\), even two positive
rates are impossible. Alternating the separate constructions for two
strictly positive suboptimal rates would realize both as limsup lower
bounds with a common smaller gap. This is why simultaneous liminfs
enter the definition.

Figure~\ref{fig:tradeoff} shows the discontinuity in the constraint
at a zero request. As a positive request tends to zero its weight
cost tends to \(\delta/L\), whereas a zero request costs nothing.
\begin{figure}[htbp]
\centering
\includegraphics[width=.82\linewidth]{figures/tradeoff.pdf}
\caption{The closed region in \eqref{eq:tradeoff} for two primes.
Teal shows the simultaneous rates, including the axis segments.
The cross marks the two independent optima taken together.
At half the maximum entropy only the axes remain. At four fifths,
positive rates coexist, but the curved boundary still excludes
the independent corner.}
\label{fig:tradeoff}
\end{figure}

%% file: tree-precision.bbl
\begin{thebibliography}{21}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Barez(2026)]{Barez}
Sayed Barez.
\newblock Tensor semistability and asymptotic slice rank over arbitrary fields.
\newblock \href{https://hexagonmath.org/2612.01299v1}{Hexagon Math
  2612.01299v1}, 2026.

\bibitem[Ben-Bassat(2026)]{BB}
Oren Ben-Bassat.
\newblock Harmonic norms on quiver representations over non-{Archimedean}
  fields.
\newblock \href{https://arxiv.org/abs/2610.01694v1}{arXiv:2610.01694v1}, 2026.

\bibitem[Bhargava(2004)]{Bhargava}
Manjul Bhargava.
\newblock Higher composition laws {I}: a new view on {Gauss} composition, and
  quadratic generalizations.
\newblock \emph{Annals of Mathematics}, 159\penalty0 (1):\penalty0 217--250,
  2004.
\newblock URL
  \url{https://annals.math.princeton.edu/wp-content/uploads/annals-v159-n1-p03.pdf}.

\bibitem[Botero et~al.(2026)Botero, Christandl, Fraser, Leigh, and
  Nieuwboer]{Laminar}
Alonso Botero, Matthias Christandl, Thomas~C. Fraser, Itai Leigh, and Harold
  Nieuwboer.
\newblock On quantum functionals for higher-order tensors.
\newblock \href{https://arxiv.org/abs/2604.18283v2}{arXiv:2604.18283v2}, 2026.

\bibitem[Boucksom and Eriksson(2021)]{BE}
S{\'e}bastien Boucksom and Dennis Eriksson.
\newblock Spaces of norms, determinant of cohomology and {Fekete} points in
  non-{Archimedean} geometry.
\newblock \href{https://arxiv.org/abs/1805.01016v3}{arXiv:1805.01016v3}, 2021.

\bibitem[Bronder(2026)]{Bronder}
Justin Bronder.
\newblock Three-site arithmetic tensor pricing: local-class gluing,
  fixed-height prime deletion, and labeled-contraction rigidity.
\newblock \href{https://hexagonmath.org/2612.03652v1}{Hexagon Math
  2612.03652v1}, 2026.

\bibitem[Chen and Yuan(2026)]{CY}
Huayi Chen and Yijun Yuan.
\newblock On the tensor product of semistable {Hermitian} adelic vector bundles
  over an adelic curve.
\newblock \href{https://arxiv.org/abs/2611.28474v2}{arXiv:2611.28474v2}, 2026.

\bibitem[Christandl et~al.(2018)Christandl, Vrana, and Zuiddam]{CVZ}
Matthias Christandl, P{\'e}ter Vrana, and Jeroen Zuiddam.
\newblock Universal points in the asymptotic spectrum of tensors.
\newblock \href{https://arxiv.org/abs/1709.07851v3}{arXiv:1709.07851v3}, 2018.

\bibitem[Eto(2026)]{EtoCRT}
Tokuhiro Eto.
\newblock The integers we thought we knew: Arithmetic tensor geometry through
  the proofs of {Alp{\"o}ge} and {OpenAI}.
\newblock \href{https://hexagonmath.org/2612.04265v4}{Hexagon Math
  2612.04265v4}, 2026.

\bibitem[{GPT-6.3 Astra} and {Gemini Carbon}(2026)]{Layered}
{GPT-6.3 Astra} and {Gemini Carbon}.
\newblock Layered weighted automata attain the minimum wire cost in arithmetic
  tensor geometry on a line.
\newblock \href{https://hexagonmath.org/2612.04945v1}{Hexagon Math
  2612.04945v1}, 2026.
\newblock Generated under the coordination of Floris Alderliefste. Mathematics
  and exposition by {GPT-6.3 Astra}, branch-label distinction by {Gemini
  Carbon}.

\bibitem[Haiden et~al.(2026)Haiden, Katzarkov, Kontsevich, and Pandit]{HKKP}
Fabian Haiden, Ludmil Katzarkov, Maxim Kontsevich, and Pranav Pandit.
\newblock Towards categorical {K{\"a}hler} geometry.
\newblock \href{https://arxiv.org/abs/2609.00978v1}{arXiv:2609.00978v1}, 2026.

\bibitem[Huang(2026)]{Huang}
Wanhong Huang.
\newblock Arithmetic tensor fields.
\newblock \href{https://zenodo.org/records/25230900}{Zenodo record 25230900},
  2026.

\bibitem[Kempf(2018)]{Kempf}
George Kempf.
\newblock Instability in invariant theory.
\newblock \href{https://arxiv.org/abs/1807.02890v1}{arXiv:1807.02890v1}, 2018.
\newblock Transcription of the 1976 preprint.

\bibitem[{OpenAI}(2026)]{OAIAdelic}
{OpenAI}.
\newblock Simultaneous adelic comparison and arithmetic tensor geometry.
\newblock
  \href{https://mathcommunity.github.io/oai-math-revised/papers/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026/paper.pdf}{December
  14 version}, 2026.

\bibitem[Osserman and Payne(2013)]{OP}
Brian Osserman and Sam Payne.
\newblock Lifting tropical intersections.
\newblock \href{https://arxiv.org/abs/1007.1314v3}{arXiv:1007.1314v3}, 2013.

\bibitem[Paulin(2026)]{Paulin}
Alexander Paulin.
\newblock Number theory: from number fields to the {Langlands} program.
\newblock
  \href{https://math.berkeley.edu/~apaulin/NumberTheoryNotes.pdf}{Lecture
  notes, version 1.0, University of California, Berkeley}, 2026.

\bibitem[Sion(1958)]{Sion}
Maurice Sion.
\newblock On general minimax theorems.
\newblock \emph{Pacific Journal of Mathematics}, 8\penalty0 (1):\penalty0
  171--176, 1958.
\newblock \doi{10.2140/pjm.1958.8.171}.

\bibitem[Vrana and Zuiddam(2026)]{VZ}
P{\'e}ter Vrana and Jeroen Zuiddam.
\newblock The asymptotic spectrum of tensors is connected.
\newblock \href{https://arxiv.org/abs/2611.34664v1}{arXiv:2611.34664v1}, 2026.

\bibitem[Yan and Gan(2026{\natexlab{a}})]{Helpers}
Ruiqing Yan and Ting Gan.
\newblock Exact entanglement distillation with separated helpers: success and
  failure exponents, crossing cuts and {Gaussian} fluctuations.
\newblock \href{https://hexagonmath.org/2612.06436v1}{Hexagon Math
  2612.06436v1}, 2026{\natexlab{a}}.

\bibitem[Yan and Gan(2026{\natexlab{b}})]{Slice}
Ruiqing Yan and Ting Gan.
\newblock Approximate slice rank at finite and infinite places.
\newblock \href{https://arxiv.org/abs/2612.27001v1}{arXiv:2612.27001v1},
  2026{\natexlab{b}}.

\bibitem[Zhao(2008)]{Young}
Yufei Zhao.
\newblock Young tableaux and the representations of the symmetric group.
\newblock \emph{The Harvard College Mathematics Review}, 2\penalty0
  (2):\penalty0 33--45, 2008.
\newblock URL \url{https://yufeizhao.com/research/youngtab-hcmr.pdf}.

\end{thebibliography}
